\documentclass[12pt,leqno]{amsart}
\usepackage{amssymb}
\usepackage[letterpaper,asymmetric,text={15cm,20cm},
            left=3.04cm,top=\dimexpr1in-1cm+37pt\relax]{geometry}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{conjecture}[theorem]{Conjecture}

\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\IBr}{IBr}
\DeclareMathOperator{\bl}{bl}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Def}{Def}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\pr}{pr}

\newcommand{\cH}{\mathcal H}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathcal P}
\newcommand{\Qab}{\mathbb Q^{\mathrm{ab}}}
\newcommand{\cC}{\mathcal C}
\newcommand{\cS}{\mathcal S}
\newcommand{\cR}{\mathcal R}
\newcommand{\GCTC}{\mathrm{GCTC}}
\newcommand{\Op}{O_p}
\newcommand{\F}{\mathbb F}

\begin{document}

\title[Galois character triple conjecture]{On the Galois character triple conjecture}
\begin{abstract}
We formulate a Galois refinement of the character triple conjecture and reduce it to the
same assertion for covering groups of nonabelian simple groups. We prove that the
ordinary character triple conjecture implies Dade's inductive conjecture. The block
condition on intermediate groups with cyclic quotient determines the augmentation of the
residual Clifford extension. The Galois refinement implies two conjectures of Navarro,
the Galois Alperin--McKay conjecture and the blockwise Galois Alperin weight
conjecture. For the reduction we lift a modular correspondence over a block of central defect to ordinary
characters of arbitrary height.
\end{abstract}
\maketitle

\section{Introduction}

Let $p$ be a prime. We consider finite groups and their $p$-blocks.
The character triple conjecture, due to Sp\"ath \cite[Conjecture~6.3]{Sp}, asks
for a matching between the characters of the stabilizers of
$p$-chains of even and odd length.
We use the formulation for normal $p$-chains given by Rossi
\cite[Conjecture~2.2]{Rp}.

The Galois refinements of local-global counting conjectures considered
here go back to Navarro's work on the McKay and Alperin--McKay
conjectures \cite[Conjectures~A and~B]{Nav04}. For the character
triple conjecture we ask whether one can choose both the matching
and the isomorphisms of character triples compatibly with the action
of Galois automorphisms. Notice that
a group automorphism and a field automorphism may fix a character
jointly even though neither of them fixes it individually.

Let $\cH=\cH_p$ be the subgroup of $\operatorname{Gal}(\Qab/\mathbb Q)$ consisting of the
automorphisms which act on all roots of unity of order prime to $p$ by a common integral
power of the Frobenius $z\mapsto z^p$. Negative powers refer to the inverse automorphism.
We fix a place over $p$. By \cite[Theorem~2.1]{Nav04}, $\cH$ preserves this place. It
acts on block idempotents by acting on coefficients. Since coefficient projection
commutes with this action, so does block induction. All actions on finite sets below
factor through finite groups. We use right actions, with $Y^a=a^{-1}Ya$ and
$\chi^{a,\gamma}(y)=\gamma(\chi(aya^{-1}))$ for $y\in Y^a$.

Let $G\unlhd A$ and let $Z$ be a central $p$-subgroup of $G$. A normal $p$-chain in $G$
starting at $Z$ is a chain of $p$-subgroups
\[
 \sigma=(Z=P_0<P_1<\cdots<P_n),\qquad P_i\unlhd P_n\quad(0\le i\le n).
\]
Write $|\sigma|=n$, $D(\sigma)=P_n$, and $X_\sigma=\bigcap_iN_X(P_i)$ for $X\le A$. For
a $p$-block $B$ of $G$ let $\cC_d(B,Z)^\pm$ consist of the pairs $(\sigma,\chi)$ with
$\sigma$ as above, of even or odd length respectively, and
\[
 \chi\in\Irr(G_\sigma),\qquad
 d(\chi):=v_p(|G_\sigma|/\chi(1))=d,\qquad \bl(\chi)^G=B.
\]
For an overgroup $X$, the superscript in $b^X$ denotes Brauer block induction. Let
$\Def(B)$ denote the set of defect groups of $B$ and put $d(B)=v_p(|D|)$ for
$D\in\Def(B)$. Write $[x]_G$ for the $G$-orbit of a pair $x$. The same notation for
chains and pairs will be used with a normal initial $p$-subgroup in auxiliary arguments.

Let us make precise what we require of two pairs
$x_i=(\sigma_i,\chi_i)$, $i=1,2$.
Put $H_i=A_{\sigma_i,\chi_i}$, $M_i=G_{\sigma_i}$. Suppose that their orbits have the
same stabilizer in $(N_A(Z)/G)\times\cH$. Then $GH_1=GH_2=:Y$ and $H_i/M_i=Y/G=:F$ by
the natural maps. Recall that $\PP_i$ is associated with $(H_i,M_i,\chi_i)$ if its
restriction to $M_i$ affords $\chi_i$ and multiplication is exact when either argument
belongs to $M_i$. In the Galois version we require the projective representations to be
defined over $\Qab$ and their factor sets to have values in roots of unity. For the
ordinary block condition we use Sp\"ath's relation
\begin{equation}\label{eq:ordinary}
 (H_1,M_1,\chi_1)\sim_G(H_2,M_2,\chi_2)
\end{equation}
in \cite[Definition~3.6 and Remark~3.7]{Sp}. Thus there are defect groups $D_i$ of
$\bl(\chi_i)$ with $C_Y(D_i)\le H_i$. The associated representations have the same
factor set $\alpha$ on $F$ and the same scalars on $C_Y(G)$. For $G\le J\le Y$ and every
irreducible projective representation $R$ of $J/G$ with factor set $\alpha^{-1}$, put
\[
 \psi_i=\operatorname{tr}\bigl(\PP_i|_{J\cap H_i}\otimes R\bigr)
 \qquad(i=1,2),
\]
where $R$ is inflated along $J\cap H_i\to J/G$. The block condition is
$\bl(\psi_1)^J=\bl(\psi_2)^J$ for all these choices. The $\psi_i$ exhaust the irreducible
characters of $J\cap H_i$ above $\chi_i$ by \cite[Theorem~3.3]{Sp}.

For $s=(aG,\gamma)$ in the common stabilizer choose $a_i\in aG$ such that
$x_i^{a_i,\gamma}=x_i$. The comparison functions are determined by
\begin{equation}\label{eq:mu}
 \gamma\bigl(\PP_i(a_i h a_i^{-1})\bigr)
   =\mu_{i,s}(hG)\,T_i\PP_i(h)T_i^{-1}\qquad(h\in H_i)
\end{equation}
for suitable invertible matrices $T_i$. In fact, $a_i$ normalizes
$H_i$ and the two representations agree up to equivalence on $M_i$.
Hence the scalar function $\mu_{i,s}$ exists and is unique by
Schur's lemma. A different choice of $a_i$ only changes the
intertwiner. Here we have applied the comparison for $\cH$-triples
in \cite{NSV} to orbits of pairs.

\begin{conjecture}[Galois character triple conjecture]\label{conj:gctc}
Let $G\unlhd A$, $Z\le Z(G)$ a $p$-subgroup, $B$ a block of $G$ whose defect groups
strictly contain $Z$, and $d\ge0$. There is an $(N_A(Z)\times\cH)_B$-equivariant
bijection
\[
 \cC_d(B,Z)^+/G\longrightarrow\cC_d(B,Z)^-/G
\]
such that for corresponding orbits there are representatives for which the same pair of
projective representations gives \eqref{eq:ordinary} and satisfies
$\mu_{1,s}=\mu_{2,s}$ for every $s$ in the common stabilizer of the two orbits in $(N_A(Z)/G)\times\cH$.
\end{conjecture}

Notice that the stabilizer of either orbit fixes $B$ by block
induction. So the two stabilizers in the statement are indeed
equal by equivariance. We will say that $\GCTC$ holds for $G$
if Conjecture~\ref{conj:gctc} holds for all $A,Z,B,d$ as above.
In particular, $\GCTC$ implies the ordinary character triple
conjecture \cite[Conjecture~2.2]{Rp}. To see this, simply restrict
the action to $N_A(Z)_B\times\{1\}$ and keep \eqref{eq:ordinary}.
There is no condition on the residues of the character degrees.

Dade refined the alternating sums of \cite{DI,DII} by retaining first the Clifford
extension and then a map into its residual extension \cite{Dfinal}. Sp\"ath
\cite[Proposition~6.4]{Sp} proved that the character triple conjecture implies Dade's
extended projective conjecture. The next theorem answers the question about the inductive
conjecture raised in \cite[p.~1073]{Sp}. It uses only the ordinary character triple
conjecture.

\begin{theorem}\label{thm:dade}
If the ordinary character triple conjecture holds for all finite groups at $p$, then
Dade's inductive conjecture (Conjecture~\ref{conj:dade} below) holds at $p$.
\end{theorem}

Navarro \cite[p.~1139]{Nav04} suggested considering the Galois action in Dade's
conjectures. Conjecture~\ref{conj:gctc} retains the action of group
automorphisms and the isomorphisms of character triples.

In Sections~\ref{sec:height} and~\ref{sec:gaw} we state two conjectures of
Navarro \cite[Conjecture~B and p.~1139]{Nav04}, the Galois Alperin--McKay
conjecture and the blockwise Galois Alperin weight conjecture.

Kessar and Linckelmann \cite[Theorem~1]{KL} showed that Dade's ordinary
conjecture implies the Alperin--McKay conjecture. For the Galois
Alperin--McKay conjecture we get a bijection
which also respects automorphisms and central characters. Write
$\Irr_0(B)$ for the height zero characters of $B$, $B_D$ for the Brauer correspondent in
$N_G(D)$, and $\Irr_0(B\mid\lambda)$ for the characters in $\Irr_0(B)$ lying above
$\lambda$.

\begin{theorem}\label{thm:amn}
Suppose that $\GCTC$ holds for all finite groups at $p$. Let $D$ be a defect group of a
block $B$ of $G$, $Z\le Z(G)$ a $p$-subgroup, and $\lambda\in\Irr(Z)$. Then there is an
$(\Aut(G)_{D,Z}\times\cH)_{B,\lambda}$-equivariant bijection
\[
       \Irr_0(B\mid\lambda)\longrightarrow\Irr_0(B_D\mid\lambda).
\]
In particular, the Galois Alperin--McKay conjecture
(Conjecture~\ref{conj:gam} below) holds at $p$.
\end{theorem}

For the second conjecture, recall that a weight is a pair
$(Q,\varphi)$ where $Q$ is a $p$-subgroup and $\varphi$ is a
defect zero character of $N_G(Q)/Q$. Its block is $\bl(\varphi)^G$, with inflation understood.
Denote the weights of $B$ by $\mathcal W(B)$. On Brauer characters and weights the Galois
action factors through the action on roots of unity of order prime to $p$. Write
$\Gamma_B$ for the stabilizer of $B$ in $\operatorname{Gal}(\overline{\F}_p/\F_p)$.

\begin{theorem}\label{thm:hy}
Suppose that $\GCTC$ holds for all finite groups at $p$. Then for every block $B$ of
every finite group $G$ there is a $\Gamma_B$-equivariant bijection
\[
             \IBr(B)\longrightarrow\mathcal W(B)/G .
\]
Thus the blockwise Galois Alperin weight conjecture
(Conjecture~\ref{conj:gaw} below) holds at $p$.
\end{theorem}

The modern approach to reducing local-global counting conjectures
to inductive conditions on nonabelian simple groups began with the
work of Isaacs, Malle and Navarro on the McKay conjecture
\cite[Theorem~B]{IMN}. In the case of $\GCTC$ it suffices to
verify the conjecture itself for the covering groups of the
simple groups in question.

Let $\cS_p(G)$ be the set of nonabelian simple sections of $G$ of
order divisible by $p$, up to isomorphism. A covering group of $S$
means a perfect central extension of $S$.

\begin{theorem}\label{thm:reduction}
If $\GCTC$ holds at $p$ for every covering group of every $S\in\cS_p(G)$, then $\GCTC$ holds for $G$ at $p$.
\end{theorem}

For the ordinary character triple conjecture this is a theorem of
Rossi \cite[Theorem~6.7]{Rossi}. Following \cite[Section~5]{Rossi},
we distinguish between chains contained in a given normal subgroup
and those leaving it. For the latter we repeat the argument with
centralizers. In this way we only have to apply
Conjecture~\ref{conj:gctc} with a central initial term. If the
covered block has central defect, we need a correspondence for
ordinary characters of arbitrary height. In Theorem~\ref{thm:dgn}
we obtain such a correspondence by lifting the modular matrices of
Feng, Fu and Zhou \cite[Section~6]{FFZ}. The same pair of projective
representations then gives both the block isomorphism and the
equality of the functions in \eqref{eq:mu}.

We prove Theorems~\ref{thm:dade}, \ref{thm:amn} and~\ref{thm:hy}
in Section~\ref{sec:consequences}. Section~\ref{sec:reduction}
is devoted to the proof of Theorem~\ref{thm:reduction}. In
Section~\ref{sec:lift} we deal with a normal subgroup whose
covered block has central defect. In Section~\ref{sec:components}
we use the hypothesis on covering groups to obtain a matching
on a central product of components and then complete the reduction.

\section{Chains and block induction}\label{sec:prelim}

We fix an embedding of the cyclotomic numbers in an algebraic closure of $\mathbb Q_p$
inducing our place. We enlarge the splitting system $(F,\OO,k)$ as needed for the
finitely many groups under consideration. In calculations over $k$ we use the same letter
for a block and its idempotent. Write $\pr_L$ for the projection retaining the group
elements in $L$, and $\omega_c$ for the central character of a block $c$ over $k$.

\begin{lemma}\label{lem:brauer}
Let $P$ be a $p$-subgroup of $X$ and $PC_X(P)\le L\le N_X(P)$. For blocks $c$ of $L$ and $B$ of $X$ we have
\[
 c^X=B\quad\Longleftrightarrow\quad c\Br_P(B)=c .
\]
If $P$ is a defect group of $B$, then $\Br_P(B)$ is the idempotent of $B_P$ in
$kN_X(P)$. If $U\unlhd X$ is a $p$-subgroup of $P$ and $q$ denotes the quotient
projection, then $q\Br_P(v)=\Br_{P/U}(qv)$ for $v\in(kX)^P$.
\end{lemma}
\begin{proof}
The first assertions are the normalizer form of Brauer correspondence and the first main
theorem, see \cite[Proposition~1.11 and Theorem~1.12]{Sam}. In terms of central
characters, $\omega_c\pr_L$ on $Z(kX)$ equals $\omega_c\Br_P$. Indeed terms on nontrivial
$P$-orbits in $L$ vanish upon passage to $L/P$, and $P$ acts trivially on every simple
$kL$-module. The last assertion follows by the same count within each $P$-stable coset of
$U$.
\end{proof}

In the notation of Lemma~\ref{lem:brauer}, let $Q$ be a defect group of $c$.
Then $P\le Q$ and $C_X(Q)\le L$. Applying $\Br_Q^L$ to the
product $c\Br_P^X(B)$ gives
\begin{equation}\label{eq:local-test}
 c^X=B\quad\Longleftrightarrow\quad c_Q\Br_Q^X(B)=c_Q ,
\end{equation}
where $c_Q$ is the Brauer correspondent of $c$ in $N_L(Q)$.
Indeed, the product is either $0$ or $c$, and $\Br_Q^L(c)=c_Q\ne0$.
Moreover, projecting first onto $C_X(P)$ and then onto $C_L(Q)$
amounts to projecting onto $C_X(Q)$.
In particular, if $c^X=B$, then $Q$ is contained in a defect
group of $B$.

For a normal chain take $P=D(\sigma)$ and $L=X_\sigma$. Then $PC_X(P)\le L\le N_X(P)$.
Every defect group of every block of $L$ contains $P$. We also use the defect
intersection theorem for a covered block of a normal subgroup
\cite[Proposition~1.17]{Sam}. If $X\unlhd Y=XH$ and $H$ is the stabilizer of a chain and
its character in $Y$, then for a defect group $D$ of the local block we have $C_Y(D)\le
Y_\sigma=X_\sigma H=H$.

\begin{lemma}\label{lem:centralquot}
Let $W\le Z(X)$, $\bar X=X/W$ and let $U\unlhd X$ be a
$p$-subgroup containing $W_p$. Taking images identifies normal
chains starting at $U$ with those starting at $UW/W$, preserving
lengths and identifying stabilizers modulo $W$. In particular,
$O_p(X)$ corresponds to $O_p(\bar X)$. The blocks of $X$ over the trivial character of $W_{p'}$
correspond to the blocks of $\bar X$. This respects the induction test in
Lemma~\ref{lem:brauer} for chain stabilizers. For inflated characters and for
corresponding blocks the defect in $X$ is the defect in $\bar X$ plus $v_p(|W|)$.
\end{lemma}
\begin{proof}
The preimage of a $p$-subgroup has a unique Sylow $p$-subgroup, since it is the product
of any such subgroup and $W$. This gives the inverse on chains
and preserves normality by uniqueness. In particular, the Sylow
$p$-subgroup of the inverse image of $O_p(\bar X)$ is normal in $X$,
so it equals $O_p(X)$. Apply the central
quotient theorems for blocks and defect groups \cite[Theorems~1.23 and~1.24]{Sam}, as in
\cite[pp.~1089--1090]{Sp}. The quotient projection commutes with the Brauer map by the
coset argument in Lemma~\ref{lem:brauer}, also for the central $p'$-part. Apply it to the
product in that lemma, which is zero or the local primitive idempotent. The character
formula follows from equality of degrees.
\end{proof}

We will use the following observation about character induction.
Let $X\le L\le J$ and let $\psi\in\Irr(X)$ with $\psi^L$
irreducible. Write $\omega_\psi=\omega_{\bl(\psi)}$. On $Z(kJ)$
we have
\begin{equation}\label{eq:traceind}
 \omega_{\psi^L}\pr_L=\omega_\psi\pr_X .
\end{equation}
In fact, summing the induction formula over the intersection of
a $J$-class $\mathcal K$ with $L$ gives
\[
 \frac{\psi^L((\mathcal K\cap L)^+)}{\psi^L(1)}
 =\frac{\psi((\mathcal K\cap X)^+)}{\psi(1)} ,
\]
where $+$ denotes the sum of the elements. Both sides are
integral at the chosen place since the sums are central. Reduction
gives \eqref{eq:traceind}. In particular, if $X\le J'\le J$ and
$c=\bl(\psi)^{J'}$ is defined, then
$\omega_{\psi^L}\pr_L=\omega_c\pr_{J'}$, since
$\pr_X\pr_{J'}=\pr_X$. We do not have to assume that $c^J$ is defined.

One obtains associated representations with the required coefficients by extending the
given character separately over each cyclic subgroup of the quotient. Realize each
extension over $\Qab$ with the same representation of the normal subgroup, and use its
matrix at a chosen coset representative. These matrices have finite order. Taking
determinants shows that the factors and comparison functions have values in roots of
unity. Multiplying by a cochain $f$ changes \eqref{eq:mu} by the factor
$\gamma(f(aha^{-1}G))/f(hG)$. Thus a simultaneous change preserves compatibility. For
successive comparisons one may identify the representations at the common character by
conjugation and such a change of cochain. Indeed, after identifying the restrictions,
Schur's lemma gives a scalar on each coset. Each scalar has finite order by taking a
power equal to the order of that coset and using the root of unity factor sets. The
ordinary correspondences then compose by the common projective parameter, and the
comparison functions agree at the ends. Compare \cite[Lemmas~1.6 and~1.7]{NSV}
for the corresponding transformations for $\cH$-triples.
For an ordinary stabilizer element the function
depends only on the factor set, being
\begin{equation}\label{eq:pure}
 \mu_{t,1}(f)=\alpha(t,t^{-1})/
        \bigl(\alpha(t,f)\alpha(tf,t^{-1})\bigr)
 \qquad(t,f\in F).
\end{equation}

When two normal chains have a prescribed term $U$, one can first compare in $N_G(U)$
with ambient group $N_A(U)$ and then restore $G$, provided their stabilizers are
unchanged. The common quotient embeds in $A/G$ since $N_A(U)\cap G=N_G(U)$. The same
holds for the mixed stabilizers. An intermediate subgroup of $GH_i$ cuts out the
corresponding intermediate subgroup of $N_G(U)H_i$. The two induced blocks agree at the
larger group by transitivity, or equivalently by composing central forms with successive
projections. The centralizer condition follows from the terminal term and
$C_A(G)\le C_{N_A(U)}(N_G(U))$. On a union of blocks we choose maps on orbit
representatives and transport them. This is well defined by equivariance for the
stabilizers.

\begin{lemma}\label{lem:radical}
Let $H\unlhd A$ and let $U\unlhd H$ be a $p$-subgroup normalized by $A$.
A chain $(P_0,\ldots,P_n)$ starting at $U$ is called radical if
\[
  P_i=O_p(H_{(P_0,\ldots,P_i)})\qquad(0\le i\le n).
\]
Every radical chain is normal. Among normal chains starting at $U$, the nonradical chains admit an
$A$-equivariant involution reversing parity and preserving the full
chain stabilizer in $A$. It follows that if $U<O_p(H)$ all pairs
cancel. If $U=O_p(H)$, a matching for normal chains yields one for
radical chains, with the same character triple conditions. This holds
both with and without the Galois conditions.
\end{lemma}
\begin{proof}
By definition, the last term of a radical chain normalizes all
the terms of the chain. We recall the cancellation argument of
\cite[Lemma~2.3]{Rp} and \cite[proof of Theorem~5.2]{Rossi} since
we need to know what happens to the stabilizers.
Put $V_i=O_p(H_{(P_0,\ldots,P_i)})$. Each $V_i$ contains $P_i$ by
normality. Choose the last $i$ for which $V_i>P_i$. If $i<n$, put
$Y=H_{(P_0,\ldots,P_i)}$. Then $P_{i+1}\le Y$ and
$O_p(N_Y(P_{i+1}))=P_{i+1}$. Hence $V_i\le P_{i+1}$. Otherwise
$N_{V_iP_{i+1}}(P_{i+1})$ would be a strictly larger normal
$p$-subgroup of $N_Y(P_{i+1})$.

Insert $V_i$ just after $P_i$ or remove it if already there.
If it is appended at the end it normalizes the entire prefix.
Otherwise the terminal group normalizes it. All later prefix
stabilizers are unchanged because the stabilizer of the prefix
through $P_i$ normalizes $V_i$, even in $A$. In the insertion
case the new term equals the $p$-core of its own prefix stabilizer
in $H$. The designated index therefore stays the same. This proves
the assertion on chains.

Keep the character unchanged. The two triples coincide and the
centralizer condition holds by normality. Thus this gives a matching
on nonradical pairs. If $U<O_p(H)$ every chain is nonradical.
Otherwise superimpose this matching and the given matching on
the orbits of all pairs. The paths with radical endpoints begin
and end with the given matching and have odd length. Pair their
endpoints. The construction is equivariant and the comparisons
compose as above, choosing common representatives at each successive
vertex. This proves the assertion.
\end{proof}

\section{Consequences of the character triple conjectures}
\label{sec:consequences}

\subsection{Dade's inductive conjecture}
\label{sec:dade}

Only the ordinary character triple conjecture is needed here.
To see what has to be shown in addition to the result of
Sp\"ath \cite[Proposition~6.4]{Sp}, suppose that we have already
identified the two Clifford extensions. The two maps into the
residual extension can still differ by a linear character.
We will determine this character by comparing blocks.

For this subsection we use the coefficient system and notation of \cite[Sections~4 and~5]{Dfinal}. Let
$G\unlhd E$, write $\pi:E\to\bar E=E/G$, and let $K$ be the
fraction field of a discrete valuation ring $\OO$ with maximal ideal
$\mathfrak m$ and residue field $k$ of characteristic $p$. Assume that
$K$ has characteristic zero. Fix a central extension of $E$ by
$K^\times$ which is totally split over $K$, so the associated twisted
group algebra of every subgroup of $E$ is split over $K$. Write $A[E]$ for its twisted group
algebra and $D[E]$ for the unique maximal graded $\OO$-order
\cite[Theorem~7.8]{DII}. For $H\leq E$ we use $A[H]$ and $D[H]$ for the
corresponding sums of homogeneous components. The projective characters
of $H$ in this subsection are the characters of $A[H]$. Their blocks are
those of $D[H]$, and an irreducible character $\varphi$ has defect
$v_p(|H|/\varphi(1))$.

Fix a block $B$ of $D[G]$ and put
$R=C_{\bar E}(B)$, in the notation of \cite[p.~54]{Dfinal}.
Thus $R$ is Dade's ramification group in $\bar E_B$. Denote the
Clifford extension of $R$ by $k^\times$ associated with $B$ by
$\mathcal U_B$. We recall the description by homogeneous units to
specify how we restrict this extension. Write $e_B$ for the block
idempotent and $\omega_B$ for its central character. In the grading
by $\bar E_B$ of
\[
  e_B C_{D[E_B]}(D[G])
\]
the degrees supporting homogeneous units form $R$. The homogeneous
units, taken modulo the units in the identity component
$e_B Z(D[G])$ with central character $1$, give $\mathcal U_B$.
Here $E_B=\pi^{-1}(\bar E_B)$.

Let $C=(P_0<\cdots<P_n)$ be a radical $p$-chain in $G$, in the sense of Lemma~\ref{lem:radical}. Thus
$P_i=\Op(N_G(P_0<\cdots<P_i))$ for $0\leq i\leq n$.
Put $M=N_G(C)$ and take $\varphi\in\Irr(A[M])$ with
$\bl(\varphi)^G=B$. For $x=(C,\varphi)$ put
\[
 H_x=N_E(C,\varphi),\qquad F_x=\pi(H_x).
\]
The Clifford extension $\mathcal X_x$ of $F_x$ by $K^\times$ is the
group of homogeneous units of the totally split twisted group algebra
\[
 L_x=C_{A[H_x]e_\varphi}(A[M]e_\varphi),
\]
where $e_\varphi$ is the primitive central idempotent of $A[M]$
corresponding to $\varphi$
\cite[(11.14) and Propositions~11.15 and~11.20]{DII}.
Write $\overline{\mathcal X}_x$ for the corresponding residual
extension. It is obtained by taking the homogeneous units of the
maximal graded order of $L_x$ modulo $1+\mathfrak m$ in its scalar
subgroup. By \cite[(5.2), (5.3) and (5.4)]{Dfinal} we have
$R\leq F_x\leq\bar E_B$ and a canonical monomorphism
\[
 \kappa_x:\mathcal U_B\longrightarrow\overline{\mathcal X}_x
\]
over the inclusion of $R$ in $F_x$, inducing the identity on $k^\times$.
Its two factors are the Brauer map at $P_n$ for the block
$b=\bl(\varphi)$ and the map from the Clifford extension of $b$
to the residual extension of $\varphi$. The map $\kappa_x$ intertwines
the action of $F_x$ on the source with conjugation on the target.

Fix $R\leq F\leq\bar E_B$. Following \cite[Definition~5.5]{Dfinal},
an augmented extension $\mathcal D=(\mathcal X,\kappa)$ over $F$
consists of a totally split central extension
\[
 1\longrightarrow K^\times\longrightarrow\mathcal X
   \longrightarrow F\longrightarrow 1
\]
and an $F$-equivariant monomorphism
$\kappa:\mathcal U_B\to\overline{\mathcal X}$ into its residual extension.
The map $\kappa$ induces the identity on $k^\times$ and the inclusion
$R\hookrightarrow F$ on the quotients. Here $F$ acts on $\mathcal U_B$
by restriction of the $\bar E_B$-action and on $\overline{\mathcal X}$
by conjugation through lifts.

In particular, $(\mathcal X_x,\kappa_x)$ is an augmented extension
over $F_x$. The augmented extensions for $x$ and $x'$ are isomorphic if
$F_x=F_{x'}$ and there is an isomorphism
$y:\mathcal X_x\to\mathcal X_{x'}$ inducing the identity on the
quotient and on $K^\times$ such that
\begin{equation}\label{eq:dade-augmentation}
 \bar y\circ\kappa_x=\kappa_{x'}.
\end{equation}
Here $\bar y$ is the induced map on residual extensions. The same
definition applies to any two augmented extensions over $F$.

For a radical chain $C$ and an integer $d\geq0$, let
$k(C,B,d,\mathcal D)$ be the number of $\varphi\in\Irr(A[N_G(C)])$
such that, for $x=(C,\varphi)$,
\[
 d(\varphi)=d,\qquad \bl(\varphi)^G=B,\qquad F_x=F,\qquad
 (\mathcal X_x,\kappa_x)\simeq\mathcal D .
\]
This is the counting function of \cite[Definition~5.7]{Dfinal}.
Write $\cR(G)/G$ for a set of representatives of the $G$-orbits
of radical $p$-chains in $G$, and put $|C|=n$ for a chain with
$n+1$ terms.

\begin{conjecture}[Dade {\cite[Conjecture~5.8]{Dfinal}}]\label{conj:dade}
In the above setting, suppose that $\Op(G)=1$ and $d(B)>0$.
For every integer $d\geq0$, every $R\leq F\leq\bar E_B$ and
every augmented extension $\mathcal D$ over $F$, we have
\begin{equation}\label{eq:dade-sum}
 \sum_{C\in\cR(G)/G}(-1)^{|C|}k(C,B,d,\mathcal D)=0 .
\end{equation}
\end{conjecture}

To prove Theorem~\ref{thm:dade}, we first show how to detect
\eqref{eq:dade-augmentation} on cyclic $p'$-subgroups of $R$.
For $T\leq R$ put $J=\pi^{-1}(T)$. Since $T\leq F_x$, we have
\begin{equation}\label{eq:dade-local}
 N_J(C)=H_x\cap J,\qquad N_J(C)/M\simeq T .
\end{equation}
Indeed, each element of $N_J(C)$ has the same image in $T$ as an
element of $H_x\cap J$, and their quotient lies in $M$.
Consequently, Clifford theory for $\varphi$ gives a bijection
\[
 \Irr(L_x[T])\longrightarrow
 \Irr(A[N_J(C)]\mid\varphi),\qquad
 \rho\longmapsto\psi_x(\rho)
\]
as in \cite[Proposition~12.12 and (12.15)]{DII}.

\begin{lemma}\label{lem:dade-cyclic}
Suppose that $F_x=F_{x'}$ and that $y:\mathcal X_x\to\mathcal X_{x'}$
is an isomorphism of extensions over this group and $K^\times$.
Put $F=F_x$ and choose a set $\mathcal S$ of $p'$-elements
of $R$ whose images generate the largest $p'$-quotient of
$R/[R,F]$. Suppose that for each $s\in\mathcal S$, with
$T=\langle s\rangle$ and $J=\pi^{-1}(T)$, there is a
$\rho\in\Irr(L_x[T])$ such that
\begin{equation}\label{eq:dade-blocks}
 \bl(\psi_x(\rho))^J
 =
 \bl(\psi_{x'}(\rho\circ y^{-1}))^J .
\end{equation}
Then \eqref{eq:dade-augmentation} holds.
\end{lemma}

\begin{proof}
For $r\in R$ choose a lift $u\in\mathcal U_B$ and put
\[
 \delta(r)=\bar y(\kappa_x(u))\,\kappa_{x'}(u)^{-1}.
\]
Both $\bar y(\kappa_x(u))$ and $\kappa_{x'}(u)$ have degree
$r$, and the two maps agree on scalars. Thus $\delta(r)\in k^\times$ is
independent of $u$. Since the quotient is central, $\delta$ is
a homomorphism. Both maps are $F$-equivariant, so $\delta$
is trivial on $[R,F]$. Since $R\le F$, the quotient $R/[R,F]$
is abelian. The image of $\delta$ has order prime to $p$, as
$k$ has characteristic $p$. Hence it suffices to show that
$\delta(s)=1$ for $s\in\mathcal S$. Such a set can always be
obtained by taking the $p'$-parts of lifts of generators.

Fix $s\in\mathcal S$ and let $T$ and $J$ be as in the statement.
We first check how the maps in \cite[(5.4)]{Dfinal} restrict to $J$.
On the block side one retains precisely the components of
$e_B C_{D[E_B]}(D[G])$ of degrees in $T$. Inverses of homogeneous
units have inverse degree, and the identity component and its
central character are unchanged. Thus the ramification group is $T$
and the block extension is $\mathcal U_B|_T$, where restriction of
an extension means the inverse image of the subgroup. The same
argument applies to $b$ in $N_J(C)$. On the character side the
centralizer defining $L_x$ becomes $L_x[T]$ by
\eqref{eq:dade-local}. Its maximal graded order is obtained by
retaining the same degrees, by \cite[Theorem~7.8 and (10.1)]{DII}.
In particular reduction commutes with this restriction.

Both maps defining the augmentation restrict as well. The Brauer
map at $P_n$ retains the components indexed by elements centralizing
$P_n$ and reduces their coefficients. This operation preserves the
degree modulo $G$, and the local block idempotent $e_b$ has degree
one. The map for $\varphi$ is induced by projecting the local
centralizer to the $\varphi$-summand and passing to residual units.
The projection is multiplication by $e_\varphi$, again of degree
one, and sends the integral centralizer into the maximal graded
order by \cite[Proposition~12.7 and Lemma~13.5]{DII}.
Thus the map for $J$ is $\kappa_x|_{\mathcal U_B|_T}$.

Since $T$ is cyclic of order prime to $p$, it follows from
\cite[Lemma~6.5 and Proposition~11.20]{DII} that $L_x[T]$ is isomorphic
as a graded algebra to $KT$. The powers of a homogeneous generator
of order $|T|$ span a graded $\OO$-order. They form a basis of the
maximal graded order by \cite[Lemma~7.7 and Theorem~7.8]{DII}. In particular $\rho$ is linear and its
reduction $\bar\rho$ is a character of
$\overline{\mathcal X}_x|_T$ acting identically on $k^\times$.
The map $\kappa_x$ identifies $\mathcal U_B|_T$ with this entire
extension, since it induces the identity on both $T$ and $k^\times$.
The corresponding residual twisted algebra is split semisimple
and commutative. Each of its blocks consists of a single character.

Apply the description of block induction in
\cite[p.~56, following (5.4)]{Dfinal} with ambient group $J$.
Here the stabilizer and ramification group of $B$ in $J/G$ are
both $T$. The stabilizer of $\varphi$ in the quotient in
\eqref{eq:dade-local} is also $T$. The action on the residual
extension is by conjugation in an abelian group, so no distinct
blocks are identified by conjugation. It follows that the block
$\bl(\psi_x(\rho))^J$ corresponds under Clifford theory for $B$
to the single character
\[
 (\bar\rho\circ\kappa_x)|_{\mathcal U_B|_T}.
\]
The same description applies to $x'$. By \eqref{eq:dade-blocks}
the two characters agree, so
$\bar\rho\circ\kappa_x=\bar\rho\circ\bar y^{-1}\circ\kappa_{x'}$
on $\mathcal U_B|_T$. The two arguments of $\bar\rho$ have the
same degree. Their quotient belongs to $k^\times$, on which
$\bar\rho$ is the identity. Thus the two maps agree over $T$.
In particular $\delta(s)=1$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dade}]
Assume the character triple conjecture for all finite groups and
fix the data of Conjecture~\ref{conj:dade}. By
\cite[Theorems~6.4, 6.20 and~7.8]{DII} there is a finite central
extension $q:\widehat E\to E$ with cyclic kernel $Z$ and a faithful
linear character $\lambda$ of $Z$ such that $K\widehat E$ maps
onto $A[E]$ by a graded epimorphism sending $z\in Z$ to
$\lambda(z)$. The field $K$ totally splits $\widehat E$. Write
$\widehat H=q^{-1}(H)$ for $H\leq E$. Composition with the
epimorphism identifies $\Irr(A[H])$ with
$\Irr(\widehat H\mid\lambda)$ and is compatible with conjugation.
The corresponding injection on blocks preserves block induction,
and the defect of a covering character is the defect of the
projective character plus $a=v_p(|Z|)$. These assertions follow
from \cite[Propositions~8.1 and~9.2, Theorem~8.6, (10.1) and
Theorem~10.10]{DII}.

Since $\Op(G)=1$, we have $\Op(\widehat G)=Z_p$, the Sylow
$p$-subgroup of $Z$. The block $\widehat B$ covering $B$ has
defect groups properly containing $Z_p$ by
\cite[Theorem~9.6]{DII}. In particular they are noncentral.
Replacing each $P_i$ by the unique Sylow $p$-subgroup of
$q^{-1}(P_i)$ gives a length preserving bijection
$C\mapsto\widehat C$ on radical chains. It commutes with
conjugation and $N_{\widehat E}(\widehat C)=q^{-1}(N_E(C))$
by \cite[(2.4), (2.5) and Theorem~2.9]{DII}.

Apply the character triple conjecture to
$\widehat G\unlhd\widehat E_{\widehat B}$ at defect $d+a$,
using radical chains by Lemma~\ref{lem:radical}. The
bijection restricts to characters over $\lambda$, since the
projective representations giving a block isomorphism have the
same scalar on $Z$ by \cite[Lemma~3.4 and Definition~3.6]{Sp}.
Transporting it to $G$ pairs the $G$-orbits of the pairs
$x=(C,\varphi)$ under consideration on chains of opposite parity.
For a matched pair $x_i=(C_i,\varphi_i)$, $i=1,2$, set
$M_i=N_G(C_i)$, $H_i=H_{x_i}$ and $L_i=L_{x_i}$.
The stabilizer of $x_i$ lies in $E_B$ by compatibility of block
induction with conjugation. Its image $F_{x_i}$ is the stabilizer
of the $G$-orbit in $\bar E_B$. Thus $F_{x_1}=F_{x_2}=F$.
The stabilizers of the covering pairs are exactly $\widehat H_i$.

Choose a single pair of projective representations $\PP_i$ giving
the resulting $\widehat G$-block isomorphism between the triples
$(\widehat H_i,\widehat M_i,\widehat\varphi_i)$. Their factor
sets are the same function $\alpha$ on $F\times F$. By a simultaneous
scalar change on $F$ we can arrange that $\alpha$ has values in
roots of unity. Indeed normalize the determinants on a transversal
on the first side and take determinants in the product law.
Both representations then linearize on finite central extensions
and can be realized over $\Qab$. The change rescales the inverse
parameter by the inverse cochain, leaving the correspondences unchanged.

Let us see explicitly how the isomorphism of Clifford extensions
arises from $\PP_1$ and $\PP_2$. We will need the actual
isomorphism to compare the two Clifford correspondences.
For the construction we may work over an algebraic closure $\Omega$ of
$K$. We embed $\Qab$ in $\Omega$ compatibly with the place over
$p$, using the transitivity of the Galois action on the places
above $p$. This identifies the ordinary characters of the covering
group and preserves their blocks.

For $f\in F$ choose a representative $t_i(f)\in\widehat H_i$,
with $t_i(1)=1$. Let $a_i(f)$ be its image in the summand
$A[H_i]e_{\varphi_i}$. Identify the scalar extension of
$A[M_i]e_{\varphi_i}$ with the full matrix algebra afforded by
$\PP_i|_{\widehat M_i}$, and let $w_i(f)$ in this algebra
correspond to the matrix $\PP_i(t_i(f))$. The two units
$a_i(f)$ and $w_i(f)$ induce the same conjugation on this matrix
algebra. Hence
\[
 u_i(f)=w_i(f)^{-1}a_i(f)
\]
is a homogeneous unit of degree $f$ in $\Omega\otimes_K L_i$.
If $t_i(f)t_i(h)=m_i t_i(fh)$ with $m_i\in\widehat M_i$, then
denote the image of $m_i$ in the matrix summand by $r_i$. We have
\[
 a_i(f)a_i(h)=r_ia_i(fh),\qquad
 w_i(f)w_i(h)=\alpha(f,h)r_iw_i(fh).
\]
Since the $u_i$ centralize the matrix algebra, we obtain
\[
 u_i(f)u_i(h)=\alpha(f,h)^{-1}u_i(fh).
\]
Consequently $u_1(f)\mapsto u_2(f)$ defines a graded algebra
isomorphism $y$ after extension of scalars.

In fact, $y$ is already defined over $K$. To see this, let
$f\in F$ have order $m$.
By \cite[Lemma~6.5 and Proposition~11.20]{DII} the graded algebra
$L_i[\langle f\rangle]$ is isomorphic over $K$ to the split
group algebra $K\langle f\rangle$. Choose a unit $v_i$ of degree
$f$ in this algebra with $v_i^m=1$. Then $y(v_1)=\zeta v_2$
for some $\zeta$ with $\zeta^m=1$. Since $K$ splits
$\langle f\rangle$, we have $\zeta\in K$. This proves descent on
each homogeneous component. By uniqueness of the maximal graded
order \cite[Theorem~7.8]{DII}, $y$ identifies these orders.
It therefore gives an isomorphism of extensions
$y:\mathcal X_{x_1}\to\mathcal X_{x_2}$ over $F$ and $K^\times$
and an induced residual isomorphism $\bar y$.

For $s\in\mathcal S$ as in Lemma~\ref{lem:dade-cyclic}, put $T=\langle s\rangle$ and
$J=\pi^{-1}(T)$. Choose $\rho_1\in\Irr(L_1[T])$ and put
$\rho_2=\rho_1\circ y^{-1}$. Their scalar extensions give the
same projective parameter on $T$,
\[
 Q(f)=\rho_1(u_1(f))=\rho_2(u_2(f))\qquad(f\in T),
\]
with factor set $\alpha^{-1}|_{T\times T}$. Indeed, in the
tensor product of the matrix algebra and its centralizer the
element $a_i(f)$ is $w_i(f)u_i(f)$. Thus by
\cite[(12.15) and (12.17)]{DII} the covering character of
$\psi_{x_i}(\rho_i)$ on $\widehat J\cap\widehat H_i$ is afforded
by $Q\otimes\PP_i$, with $Q$ inflated and $\PP_i$ restricted to
this group. The two covering characters therefore correspond
under precisely the isomorphism of \cite[Theorem~3.3]{Sp}
chosen above. By \cite[Definition~3.6 and Remark~3.7(iv)]{Sp}
their blocks induce the same block of $\widehat J$.
By \cite[Theorem~10.10]{DII} this is
\eqref{eq:dade-blocks}. Lemma~\ref{lem:dade-cyclic} now yields
\eqref{eq:dade-augmentation}.

The bijection thus preserves the isomorphism class of the
augmented extension. For a fixed representative $C$ of a
$G$-orbit of chains, $N_G(C)$ acts by inner automorphisms on
$A[N_G(C)]$ and fixes all its irreducible characters. Hence
$k(C,B,d,\mathcal D)$ counts exactly the $G$-orbits of pairs of
the prescribed type above that orbit of chains. Counting the
matched orbits of the two parities proves \eqref{eq:dade-sum}.
\end{proof}

It follows from Theorem~\ref{thm:dade} that the ordinary character
triple conjecture for all finite groups at $p$ implies all seven
conjectures of Dade in \cite{Dfinal}. Indeed, as Dade observes in
\cite[p.~58]{Dfinal}, his inductive conjecture (Conjecture~5.8)
implies Conjectures~1.4, 2.5, 3.3, 4.4, 4.7 and~4.10 of the same
paper. Robinson's ordinary weight conjecture
\cite[Conjecture~4.1]{Rob} follows as well. Eaton \cite{Eaton}
proved that it is equivalent to Dade's projective conjecture
\cite[Conjecture~4.4]{Dfinal} when both are considered for all
finite groups at $p$.

\subsection{The Galois Alperin--McKay conjecture}\label{sec:height}

For $n\geq1$ write $\mathbb Q_n=\mathbb Q(\zeta_n)$, where $\zeta_n$
is a primitive $n$th root of unity. For a set of characters $\mathcal X$
with values in $\mathbb Q_n$ and $\gamma\in\operatorname{Gal}(\mathbb Q_n/\mathbb Q)$,
write $\mathcal X^\gamma=\{\chi\in\mathcal X\mid\chi^\gamma=\chi\}$.

\begin{conjecture}[Navarro {\cite[Conjecture~B]{Nav04}}]\label{conj:gam}
Let $G$ be a finite group of order $n$, let $B$ be a $p$-block of $G$
with defect group $D$, and let $B_D$ be its Brauer correspondent in
$N_G(D)$. Suppose $\gamma\in\operatorname{Gal}(\mathbb Q_n/\mathbb Q)$
satisfies $\gamma(\xi)=\xi^{p^e}$ for some integer $e\geq0$ and every
root of unity $\xi$ of order prime to $p$ in $\langle\zeta_n\rangle$.
Then
\[
  |\Irr_0(B)^\gamma|=|\Irr_0(B_D)^\gamma| .
\]
\end{conjecture}

We prove Theorem~\ref{thm:amn} by adapting the argument of Rossi
\cite[Proposition~4.3 and Theorem~4.1]{Rheight}. If $O_p(G)$
is central, we can start the chains at $O_p(G)$ and cancel all
but two types of chains. If $O_p(G)$ is not central, we
will pass to the inertia group of a linear character of $O_p(G)$
and factor out its kernel. The following lemma tells us which
blocks of the quotient to consider.

\begin{lemma}\label{lem:height-quotient}
Let $U$ be a normal $p$-subgroup of $H$ and let
$\varphi\in\Irr(U)$ be linear and $H$-invariant. Put $K=\ker\varphi$
and use bars for passage modulo $K$. Let $c$ be a block of $H$ with
defect group $D$ and let $c_D$ be its Brauer correspondent in
$L=N_H(D)$. Write $\mathcal B$ for the set of blocks of
$\bar H$ dominated by $c$ with defect group $\bar D$. Then
$U\le D$, $\bar U\le Z(\bar H)$, and inflation identifies
\[
\begin{aligned}
 \Irr_0(c\mid\varphi)
   &\simeq \coprod_{\beta\in\mathcal B}
          \Irr_0(\beta\mid\bar\varphi),\\
 \Irr_0(c_D\mid\varphi)
   &\simeq \coprod_{\beta\in\mathcal B}
          \Irr_0(\beta_{\bar D}\mid\bar\varphi),
\end{aligned}
\]
where $\beta_{\bar D}$ is the Brauer correspondent of $\beta$ in
$N_{\bar H}(\bar D)=\bar L$. Both identifications commute
with $(\Aut(H)_{U,D}\times\cH)_{c,\varphi}$.
\end{lemma}

\begin{proof}
Every defect group of $c$ contains $U$, and $[H,U]\le K$ by
invariance. Every character of $H$ over $\varphi$ restricts to $U$
as a multiple of $\varphi$, so it has $K$ in its kernel. The same
holds for $L$.

Let $\pi$ denote the quotient map on group algebras in characteristic
$p$ and write $e_c$ for the block idempotent of $c$. If $\beta$ is
dominated by $c$ and $\bar Q$ is a defect group of $\beta$, then
$e_\beta\pi(e_c)=e_\beta$. Applying $\Br_{\bar Q}$ and using
Lemma~\ref{lem:brauer} gives $\Br_Q(e_c)\ne0$, where $Q$ is the full
preimage of $\bar Q$. Hence $Q$ is contained in a defect group of
$c$. For $\theta\in\Irr_0(c\mid\varphi)$ and
$\beta=\bl(\bar\theta)$ we obtain
\[
 d(c)-\log_p|K|=d(\bar\theta)\le d(\beta)\le d(c)-\log_p|K|.
\]
Thus $\bar\theta$ has height zero and $\bar D$ is a defect group of
$\beta$. Conversely, inflation of any character in the first union
has height zero in $c$. This proves the first identification.

For any block $\beta$ of $\bar H$ with defect group $\bar D$,
Lemma~\ref{lem:brauer} gives
\[
 \Br_{\bar D}\bigl(e_\beta\pi(e_c)\bigr)
   =e_{\beta_{\bar D}}\pi(e_{c_D}).
\]
The product inside the Brauer map is either $0$ or $e_\beta$, and
$\Br_{\bar D}(e_\beta)\ne0$. Consequently $\beta$ is dominated by
$c$ if and only if $\beta_{\bar D}$ is dominated by $c_D$.
Brauer's first main theorem and the first identification applied to
$L$ give the second one. Every pair in the indicated stabilizer
preserves $K$ and acts on the quotient. Inflation and Brauer
correspondence commute with these actions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:amn}]
Put $U=O_p(G)$, $N=N_G(D)$ and $b=B_D$. Let
$\Gamma=(\Aut(G)_{D,Z}\times\cH)_{B,\lambda}$.
We argue by induction on $|G|$, allowing all choices of $Z$ and
$\lambda$ at each step. We have $Z\le U\le D$. If $U=D$, the identity
map suffices. Suppose that $U<D$ and put $d=\log_p|D|$.

Suppose first that $U\le Z(G)$. Apply Conjecture~\ref{conj:gctc}
with ambient group
$G\rtimes\Aut(G)$, initial term $U$ and defect $d$. The common scalars on $Z$ imply
that corresponding characters lie over the same character of $Z$.
Restricting to $\lambda$ gives a $\Gamma$-equivariant bijection
between the even and odd sets of $G$-orbits of pairs
$(\sigma,\theta)$ over $\lambda$.

Write $H=G_\sigma$, $P$ for the last term of $\sigma$ and
$c=\bl(\theta)$. Normality of the chain gives $P\le O_p(H)$.
For $Q\in\Def(c)$, we have $P\le Q$, and $Q$ lies in a defect
group of $B$ since $c^G=B$. Thus
\[
 d=d(\theta)\le d(c)\le d(B)=d.
\]
In particular $Q$ is $G$-conjugate to $D$ and $\theta$ has height
zero. The orbits with chain $(U)$ identify with
$\Irr_0(B\mid\lambda)$. Those with chain $(U<Q)$ and $|Q|=p^d$
identify with $\Irr_0(b\mid\lambda)$ by choosing $Q=D$ and applying
Brauer's first main theorem. Both identifications are
$\Gamma$-equivariant.

We pair the remaining orbits in opposite parities. Group the orbits
with $|P|<p^d$ by $G$-orbits of triples $(\sigma,c,Q)$, where $\sigma$ has
positive length, $c$ is a block of $H=G_\sigma$ with $c^G=B$,
$Q\in\Def(c)$ has order $p^d$, and $P<Q$. Appending $Q$ gives a
normal chain $\rho$ with $G_\rho=N_H(Q)$. Assign to it the
Brauer correspondent $c_Q$ of $c$. Then $(c_Q)^G=B$ by transitivity
of block induction. Conversely, for a chain of length at least two
ending in $Q$ of order $p^d$, the local block of a contributing pair
has defect group $Q$. Deleting $Q$ and inducing the local block to
the stabilizer of the shortened chain recovers $c$ by Brauer's first
main theorem. This matches the indices in a $\Gamma$-equivariant
way.

At each index the two fibres are $\Irr_0(c\mid\lambda)$ and
$\Irr_0(c_Q\mid\lambda)$. Indeed, the choices of $Q$ for $c$ are
$H$-conjugate, and the stabilizers of the chosen chains in $G$ act
by inner automorphisms on their respective groups. We have $H<G$,
since $U<P\le O_p(H)$. Apply induction to $H,c,Q,Z,\lambda$.
To see that the resulting bijection respects the stabilizer in
$\Gamma$ of the index, compose the automorphism component of each
stabilizing pair with an inner automorphism of $G$ so that the pair
fixes $(\sigma,c,Q)$. Its restriction to $H$, together with the
Galois component, belongs to
$(\Aut(H)_{Q,Z}\times\cH)_{c,\lambda}$. Different choices differ
by conjugation in $N_H(Q)$, which acts trivially on both
fibres. We can therefore transport the bijection from one index in
each $\Gamma$-orbit to all the others. This gives an equivariant
bijection between the remaining even and odd orbits. Cancelling
these finite $\Gamma$-sets by comparing the multiplicities of
each orbit type proves the assertion in this case.

Suppose now that $U\not\le Z(G)$. We deal with $(G,B)$ and
$(N,b)$ simultaneously. Write $(X,a)$ for either pair. By
\cite[Lemma~18.6]{DII}, applied to ordinary group algebras,
each constituent on $U$ of a height zero character of $a$ is
linear. Let $\mathcal I_X$ be the set of pairs $(\varphi,c)$
such that $\varphi\in\Irr(U)$ is linear, $\varphi|_Z=\lambda$,
$D\le X_\varphi$ and $c$ is a block of $X_\varphi$ with defect
group $D$ and $c^X=a$. Compare \cite[Theorem~18.7 and Corollary~18.13]{DII}
for the corresponding counting argument. Character induction gives a bijection
\begin{equation}\label{eq:cliff-height}
 \coprod_{(\varphi,c)\in\mathcal I_X/N}\Irr_0(c\mid\varphi)
       \longrightarrow \Irr_0(a\mid\lambda).
\end{equation}
Here we take one representative of each $N$-orbit.

Indeed, for $\chi\in\Irr_0(a\mid\lambda)$ choose a constituent
$\varphi$ of $\chi|_U$ and let $\theta$ be its Clifford
correspondent in $X_\varphi$. Then $d(\theta)=d(\chi)=d$.
Since $UC_X(U)\le X_\varphi$, block induction is defined by
Lemma~\ref{lem:brauer}, and \eqref{eq:traceind} gives
$\bl(\theta)^X=a$. By \eqref{eq:local-test} the defect groups
of $\bl(\theta)$ are contained in defect groups of $a$.
Since $d=d(\theta)\le d(\bl(\theta))\le d(a)=d$, the orders
are equal. Conjugating
in $X$, we may therefore take $D$ as a defect group of $\bl(\theta)$.
Two such choices are conjugate by Clifford theory, and we can
adjust the conjugating element in the target inertia group to
normalize $D$. In both cases $N_X(D)=N$. The stabilizer in $N$
of the resulting pair is $N_\varphi$, which acts trivially on
the fibre. Conversely every character on the left of
\eqref{eq:cliff-height} induces irreducibly with the required
defect and block.

The two index sets in \eqref{eq:cliff-height} can be identified.
In fact, put $H=G_\varphi$ and $L=N_H(D)=N_\varphi$ for
$D\le G_\varphi$. If $c$ is a block of $H$ with defect group $D$,
then
\[
 c^G=B
 \quad\Longleftrightarrow\quad c_D b=c_D
 \quad\Longleftrightarrow\quad (c_D)^N=b .
\]
The first equivalence is \eqref{eq:local-test} at $P=U$ since
$\Br_D^G(B)=b$. The second is Lemma~\ref{lem:brauer} at $D$,
since $DC_N(D)\le L$ and $\Br_D^N(b)=b$. Thus Brauer's first
main theorem gives the identification $(\varphi,c)\mapsto
(\varphi,c_D)$, compatible with conjugation by $N$ and with
the action of $\Gamma$. The corresponding fibres are
$\Irr_0(c\mid\varphi)$ and $\Irr_0(c_D\mid\varphi)$.

It remains to match these fibres. Set $K=\ker\varphi$. We have
$|H/K|<|G|$, since $H=G$ and $K=1$ would imply
$U\le Z(G)$. Use Lemma~\ref{lem:height-quotient} and apply
induction to $\bar H,\beta,\bar D,\bar U,\bar\varphi$ for each
$\beta$ in that lemma. More precisely, choose the bijection for
one $\beta$ in each orbit of
$(\Aut(H)_{U,D}\times\cH)_{c,\varphi}$. The stabilizer of $\beta$
acts on the quotient through
$(\Aut(\bar H)_{\bar U,\bar D}\times\cH)_{\beta,\bar\varphi}$.
Thus the bijections transport to all summands, and inflation gives
an equivariant bijection of the two fibres.

Finally, each element of $\Gamma$ stabilizing the $N$-orbit of
$(\varphi,c)$ can be adjusted by conjugation in $N$ to fix that
pair. Its restriction to $H$ with its Galois component belongs to
the group just used, and the ambiguity lies in $L$. Since character
induction commutes with both actions, transport over the
$\Gamma$-orbits of indices gives the required bijection.

Taking $Z=1$ gives Conjecture~\ref{conj:gam}.
Indeed, each automorphism in that conjecture extends to an element
of $\cH$ by choosing its action separately on roots of $p$-power
order and on roots of order prime to $p$. If it fixes $B$, the
bijection identifies its fixed point sets. Otherwise it also moves
$B_D$ by Brauer correspondence and both fixed point sets are empty.
\end{proof}

\subsection{The blockwise Galois Alperin weight conjecture}\label{sec:gaw}

Put $k=\overline{\F}_p$ and $\Gamma=\operatorname{Gal}(k/\F_p)$. For a
finite group $X$ and a central idempotent $e$ of $kX$, let $\IBr(X,e)$
denote the Brauer characters of the simple $kXe$-modules and
$\mathcal W(X,e)$ those of the simple projective $kXe$-modules.
Both sets are empty if $e=0$.

The stabilizer $\Gamma_e$ of $e$ under the action of $\Gamma$ on
coefficients acts on both sets by twisting the representations.

\begin{conjecture}[Navarro]\label{conj:gaw}
Let $G$ be a finite group and $B$ a block of $kG$. Let $\mathcal Q$
be a set of representatives of the $G$-conjugacy classes of
$p$-subgroups of $G$. Then there is a $\Gamma_B$-equivariant bijection
\[
 \IBr(G,B)\longrightarrow
 \coprod_{Q\in\mathcal Q}\mathcal W\bigl(N_G(Q)/Q,\bar B_Q\bigr),
\]
where $\bar B_Q$ is the image of $\Br_Q(B)$ under the quotient map
$kN_G(Q)\to k[N_G(Q)/Q]$.
\end{conjecture}

Notice that $\Gamma_B$ fixes each $\bar B_Q$ since the Brauer
homomorphism and the quotient map commute with the action on
coefficients. The set on the right is precisely the set of
$G$-orbits of weights of $B$ in Theorem~\ref{thm:hy}, with its
$\Gamma_B$-action. Indeed, restriction to the $p$-regular elements
identifies the ordinary defect zero characters of $N_G(Q)/Q$ with
the Brauer characters of its simple projective modules.
By Lemma~\ref{lem:brauer}, the inflated character has block inducing
$B$ precisely when $\bar B_Q$ acts as the identity on the corresponding
module. The choice of $Q$ leaves no further identifications, since
$N_G(Q)$ acts by inner automorphisms on its quotient.

\begin{proof}[Proof of Theorem~\ref{thm:hy}]
By \cite[Theorem~1.4(i) and (iii)]{HY}, it suffices to prove the
alternating sum formula for normal chains for every finite group.
Let $B$ be a block of $G$ of nonzero defect and let $T\le\Gamma_B$.
Choose a finite subfield of $k$ containing the coefficients of
all the block idempotents in question and the roots of unity of
order dividing $|G|_{p'}$. The image of $T$ on this field is cyclic.
Choose a power of Frobenius generating this image and lift it to
$\gamma\in\cH$ fixing all roots of unity of $p$-power order.
Thus the action of $\gamma$ on Brauer characters, via the
corresponding lifts of the roots of unity, has the same fixed
points as $T$.

Apply Conjecture~\ref{conj:gctc} with $A=G$ and $Z=1$. Sum over $d$ and take fixed points
of $\gamma$. On the fibre of a fixed chain, taking $G$-orbits imposes no further
identifications on characters, since $G_\sigma$ acts by inner automorphisms. Put
$B_\sigma=\Br_{D(\sigma)}(B)$ and write $\Irr(X,e)$ for the ordinary
irreducible characters in the blocks of $X$ occurring in $e$. By
Lemma~\ref{lem:brauer} we have
\begin{equation}\label{eq:hy}
 \sum_{\sigma/G}(-1)^{|\sigma|}\,|\Irr(G_\sigma,B_\sigma)^\gamma|=0 .
\end{equation}
The sum runs over representatives of the $G$-orbits of normal
$p$-chains starting at $1$.

For $X=G_\sigma$ and $e=B_\sigma$, Brauer's second main theorem and the generalized
decomposition matrix \cite[Theorems~1.13 and~1.14]{Sam} give
\[
 |\Irr(X,e)^\gamma|=
 \sum_{u\in X_p/X}|\IBr(C_X(u),\Br_{\langle u\rangle}(e))^T|,
\]
where $X_p/X$ denotes conjugacy classes of $p$-elements. Indeed the generalized
decomposition numbers belong to a $p$-power cyclotomic field, as seen by taking the
eigenspaces of $u$ on restriction to $C_X(u)$. Thus the invertible matrix intertwines the
two permutations. Taking the trace gives the formula.

Substitute this equality in \eqref{eq:hy} and index the result by
$G$-orbits of pairs $(\sigma,u)$ with $u$ a $p$-element of $G_\sigma$.
For $u\ne1$ put
\[
 R=D(\sigma)\langle u\rangle,\qquad V=\langle u^r\mid r\in R\rangle .
\]
Every term of $\sigma$ is normal in the $p$-group $R$. Let $P_i$
be the last term not containing $u$. We use the insertion and deletion
construction of \cite[Lemma~2.4]{Mason}, noting that $V$ depends on the
pair $(\sigma,u)$. Insert $P_iV$ immediately
after $P_i$, or delete it if already there. Indeed $P_iV$ is
normal in $R$ and lies in $P_{i+1}$ when the latter exists.

The group $R$ is unchanged. The only point to check is deletion
of the last term, when $R=P_iV$. In that case $R=P_i\langle u\rangle$,
since a maximal subgroup of $R$ containing $P_i$ and $u$ would be
normal and hence contain $V$. Thus $V$ and $P_i$ are unchanged,
and the operation is a $G$-equivariant involution on these pairs.
Every element of the chain stabilizer for the shorter chain
centralizing $u$ normalizes $R$, $V$ and $P_iV$. Hence the group
$C_{G_\sigma}(u)$ is the same for both chains. The two successive
Brauer projections retain precisely the coefficients of $B$ on
$C_G(R)$, so the idempotent is also unchanged. The paired terms
cancel. The terms with $u=1$ give
\[
 \sum_{\sigma/G}(-1)^{|\sigma|}\,|\IBr(G_\sigma,B_\sigma)^T|=0 ,
\]
as required.
\end{proof}

\section{Reduction to covering groups}\label{sec:reduction}

Let $G\unlhd A$ and let $B$ be a block of $G$. Suppose for
the moment that $Z=O_p(G)\le Z(G)$. Let $Z\le N\le G$ with
$N\unlhd A$, and let $b$ be a block of $N$ covered by $B$.
If $b$ has defect group $Z$, we cannot apply
Conjecture~\ref{conj:gctc} to $b$ with initial term $Z$.
In Section~\ref{sec:lift} we will see how to pass to a central
extension of $G/N$ when $b$ is $G$-invariant and $N\nleq Z(G)$.
If the defect groups of $b$ properly contain $Z$, we can use
matchings on the covered blocks of $N$ to deal with chains in
$N$. The case we need in Section~\ref{sec:components} is
$N=KZ$, where $K$ is the product of the components in one
$A$-orbit. For the chains leaving $N$ we follow the argument
of \cite[Section~5]{Rossi}.

Write $m(X)=|X:Z(X)|$. By a matching we mean an equivariant
bijection on orbits reversing parity and preserving character
defect, with \eqref{eq:ordinary} and \eqref{eq:mu} for the indicated
normal subgroup. As usual, it suffices to choose the projective
representations for representatives under the action on matched
pairs of orbits. We can then transport them to all other pairs.

We will also consider normal chains in $G$ starting at a normal
$p$-subgroup $U$ of $G$, with all the local characters inducing $B$
in the sense of block induction. Here $U$ need not be central.
We may replace $A$ by $N_A(U)$ or by the projection of
$(N_A(U)\times\cH)_B$, since the latter contains all the
stabilizers and transporters in question. For $U<O_p(G)$ there
is always a matching by Lemma~\ref{lem:radical}.

\subsection{Normal subgroups and blocks of central defect}\label{sec:lift}

We first record how to pass from a normal subgroup to the whole
group by Clifford theory. In Lemmas~\ref{lem:clift} and~\ref{lem:fong} we will have to induce projective
representations. Let us see how this affects the comparison functions.

Let $V=YU$ with $Y\unlhd V$ and $D=U\cap Y$. Suppose that a representation $T$ associated
with $(U,D,\eta)$ has factor set inflated from $V/Y$ and $\eta^Y$ is irreducible. For
representatives $t\in Y$ of the left cosets of $U$ in $V$, put $T(u)$ in position
$(t',t)$ if $vt=t'u$, and zero elsewhere. This gives a representation associated with
$(V,Y,\eta^Y)$ with the original factor set. Indeed $uY=vY$, so block multiplication
introduces the required factor. Changing the transversal is conjugation by a block
monomial matrix with blocks from $T(D)$. If a mixed element preserves $Y,U,\eta$, apply
it to the transversal as well. The induced comparison function is then precisely the old
one on $U/D=V/Y$. Tensoring with an inverse projective parameter commutes with this
construction.

\begin{lemma}\label{lem:clift}
Suppose $K\le G$ are normal in $A$ and $Z_0\le Z(K)$ is a $G$-invariant $p$-subgroup
normalized by $A$. Fix a block $B$ of $G$. Assume that on $K$ there are matchings
starting at $Z_0$ for all the blocks covered by $B$, in every defect, with ambient group
$A$. Then there is a matching on the $G$-orbits of pairs $(\sigma,\theta)$, with $\sigma$
a normal chain of $K$ starting at $Z_0$, $\theta\in\Irr(G_\sigma)$ and $\bl(\theta)^G=B$.
The action is that of $(A\times\cH)_B$.
\end{lemma}
\begin{proof}
We use Clifford theory as in \cite[Theorem~3.3]{Sp},
\cite[Proposition~2.8 and Lemma~2.9]{Rp}, and \cite[Section~6]{Rossi}.
For the Galois action on Clifford parameters, compare \cite[Lemma~1.9]{NSV}.
Let us first check that we can apply
the hypothesis on $K$. For a constituent $\varphi$ of
$\theta|_{K_\sigma}$, the block $b=\bl(\varphi)^K$ is covered by $B$. Indeed let
$P=D(\sigma)$ and let $e$ be the sum of the distinct $G$-conjugates of $b$. If $Be=0$,
apply $\Br_P$ and multiply by $\bl(\theta)\bl(\varphi)$. Both idempotents act as the
identity on this nonzero product by Lemma~\ref{lem:brauer}, a contradiction. Use the
matchings on the lower blocks, chosen by transport on the orbits of $(A\times\cH)_B$, and
pass from $K$-orbits to $G$-orbits. Indeed, the union of the sets of $K$-orbits is $G$-stable and
the resulting map is $G$-equivariant.

Fix matched lower pairs $(\sigma_i,\varphi_i)$ and put
\[
 M_i=K_{\sigma_i},\quad Y_i=G_{\sigma_i},\quad H_i=A_{\sigma_i,\varphi_i},
 \quad D_i=G\cap H_i,\quad Q=KH_i/K,\quad L=KD_i/K .
\]
Thus $L=(G/K)\cap Q\unlhd Q$. Let $\PP_i$ be the associated projective representations with common factor set $\alpha$
on $Q$. For an irreducible $\alpha^{-1}$-projective representation $R$ of $L$ set
\[
   \eta_i=\operatorname{tr}(\PP_i|_{D_i}\otimes R),\qquad
   \theta_i=\eta_i^{Y_i}.
\]
The notation includes inflation along the natural maps. These parameters, up to
similarity, give exactly the fibre over the lower $G$-orbit on either side. Indeed $D_i$
is the inertia group in $Y_i$, and changes of the chosen lower constituent at the fixed
chain are by $Y_i$-conjugacy. The character defects are
$d(\varphi_i)+v_p(|L|/R(1))$.

An element of the mixed stabilizer of the lower $G$-orbit may be adjusted on the first
side by $G$ to stabilize the lower pair. Write its image modulo $K$ as $(q,\gamma)$ and
take a representative in the same $K$-coset on the second side. On either side its action
on the parameter is
\[
 R(l)\longmapsto\mu_{q,\gamma}(l)\,\gamma(R(qlq^{-1})).
\]
Here $q$ can lie outside $Q$, but normalizes $Q$ and $L$. Another adjustment differs by
$D_i$ and leaves the parameter class unchanged. This proves equivariance on the fibre. We
verify below that the map restricts to the required upper block.

Let $F_0$ be the stabilizer in $Q$ of the parameter for this action with $\gamma=1$. It
contains $L$. There is an extension $E$ of $R$ as a projective representation of $F_0$
with factor set $\alpha^{-1}\operatorname{Inf}_{F_0/L}\delta$. To see this, take the
finite central extension defined by $\alpha$ and use $(l,z)\mapsto z^{-1}R(l)$ on the
preimage of $L$. By \eqref{eq:pure} its inertia group is the preimage of $F_0$. Take an
associated projective representation of that inertia group and evaluate at $(f,1)$. Its
factor set has the asserted form.

Put $U_i=(H_i)_{\eta_i}$ and $V_i=A_{\sigma_i,\theta_i}$. Clifford correspondence gives
$V_i=Y_iU_i$, $U_i/M_i=F_0$ and $V_i/Y_i=F_0/L$. On $U_i$ use $T_i=\PP_i\otimes E$, and
induce projectively to $V_i$ as above. Both representations have factor set $\delta$. For
an upper mixed stabilizer, choose representatives as in the preceding paragraph,
adjusting first by $Y_1$ to fix $\varphi_1$. They also fix $\eta_i$ with the field
action. Thus $q$ normalizes $F_0$. The representation
\[
 E'(f)=\mu_{q,\gamma}(f)\,\gamma(E(qfq^{-1}))
\]
has factor set $\alpha^{-1}\operatorname{Inf}\delta^{q,\gamma}$ by \eqref{eq:mu}. On $L$
it is similar to $R$. After making these restrictions identical, the two factor sets
agree whenever either argument is in $L$. Schur's lemma therefore gives
$E'(f)=\nu(fL)E(f)$. This is the same function on both sides, so induction gives the
required equality of comparison functions. For $c\in C_A(G)$ the two $\PP_i(c)$ have the
same scalar. Each $T_i(c)$ is scalar by irreducibility on $D_i$, hence the factor $E(cK)$
is scalar as well. Induction preserves that scalar because $c$ commutes with the chosen
representatives.

Finally let $G\le J\le GV_i$, $X_i=J\cap U_i$ and $J'=KX_1=KX_2$, the equality following
from $J'/K=F_0\cap(J/K)$. Tensor $T_i|_{X_i}$ with the same inverse parameter for
$\delta$ on $J/G$, giving characters $\psi_i$. These are irreducible by Clifford theory
over $\eta_i$. The product of $E$ with the inverse parameter is a common irreducible
inverse parameter for $\alpha$ on $J'/K$ (its restriction to $L$ is a multiple of $R$,
and the multiplicity representation is irreducible). Thus the lower block condition gives
$\bl(\psi_1)^{J'}=\bl(\psi_2)^{J'}$. The upper characters are induced from $X_i$ to
$J\cap V_i$. By \eqref{eq:traceind} the two induced central characters
on $Z(kJ)$ are both $\omega_{\bl(\psi_1)^{J'}}\pr_{J'}$.
This includes $J=G$, so the matching restricts to $B$. The terminal term gives the
required centralizer containment. Transport over lower orbits now proves the assertion.
\end{proof}

We next consider the case where the covered block is not
$G$-invariant. Here the subgroup to which we pass is the inertia
group of the block.

\begin{lemma}\label{lem:fong}
Let $U$ be a normal $p$-subgroup of $G\unlhd A$, and let $B$ be a block of $G$. We may
replace $A$ by $N_A(U)$. Suppose that $C\le G$ is normal in $A$, that $B$ covers
$b\in\operatorname{Bl}(C)$ and that $T=G_b$. Let $B_0$ be the Fong--Reynolds
correspondent in $T$. A matching for $B_0$ starting at $U$ with ambient group
\[
       A_0=\operatorname{pr}_A\big((A\times\cH)_{B,b}\big)
\]
gives a matching for $B$ starting at $U$.
\end{lemma}
\begin{proof}
We follow \cite[Section~5.1]{Rossi}, keeping track of the field
automorphisms. Notice first that for $a\in A_0$ we have $b^a=b^{\gamma^{-1}}$ for
some $\gamma\in\cH$, so $T^a=G_{b^a}=T$. Thus $T\unlhd A_0$ and $(A_0\cap A_b)\cap G=T$.
A defect group of $B_0$ is a defect group of $B$, so $U\le T$. Write $b$ also for its
integral idempotent. The distinct conjugates of $b$ are orthogonal and $B_0=Bb$ in the
corner $b\OO G b=b\OO T b$. This last identity follows since $bgb=0$ for $g\notin T$.
These are the usual Fong--Reynolds identities, see \cite[Theorem~1.19]{Sam}.

For a chain $\sigma$ in $T$ put $P=D(\sigma)$, $Y=G_\sigma$, $Y_0=T_\sigma$ and
$e=\Br_P(b)$ over $k$. For an arbitrary chain in $G$, applying $\Br_P$ to the sum of the
conjugates of $b$ retains only the $P$-stable conjugates. Indeed the sum over any
nontrivial $P$-orbit projects to zero. The surviving nonzero images are orthogonal and
distinguish the conjugates. Thus, for a chain contributing to $B$, we may conjugate to
arrange $P\le T$ and select $e\ne0$. We may have to choose the appropriate conjugate
among those supported by the character block. In this position $e\in kY_0$, its
stabilizer in $Y$ is $Y_0$, and
\[
 e\,\Br_P(B)=\Br_P(B_0).
\]
Here $C_C(P)\le Y_0$. Lift $e$ as the sum of the indicated blocks of $C_C(P)$ to $\OO
C_C(P)$. Conjugate images remain orthogonal. The equality for the reduced idempotents
identifies the relevant blocks, since idempotents in the centre of $\OO Y_0$ lift
uniquely.

If $L$ acts by conjugation on these orthogonal translates and $L_0$
stabilizes $e$, then $e\OO L e=e\OO L_0$. Over the sum of the translates this is a full
corner, with inverse on characters given by induction. Indeed a simple module is the
direct sum of its nonzero translate spaces, permuted transitively, and the $e$-space is
simple over the stabilizer. The same matrix decomposition by coset representatives holds
over $\OO$. Applying this to $Y$ gives the correspondence
$\theta_0\mapsto\theta_0^Y=\theta$ from local characters for $B_0$. A different choice of
a translate supporting the same character differs by $Y$-conjugacy. After the translate
is fixed the remaining conjugations are by $T$. This gives a bijection on chain orbits,
preserving defect by the degree formula. It commutes with $(A\times\cH)_{B,b}$, which
maps onto the stabilizer of $B$ modulo $G$ since $G$ acts transitively on the covered
blocks.

Put $V=A_{\sigma,\theta}$ and $V_0=V\cap A_b$. Every element of $V$ can be adjusted by
$Y$ to preserve $e$, hence $b$, and then it fixes $\theta_0$. Conversely every element of
$(A_0)_{\sigma,\theta_0}$ fixes $\bl(\theta_0)^T=B_0$ and hence its unique covered block
$b$ of $C$. It therefore fixes $\theta$. We obtain $V=YV_0$,
$V_0=(A_0)_{\sigma,\theta_0}$ and the natural identification $TV_0/T\simeq GV/G$. The
same adjustment works for a mixed stabilizer. On the two sides of a matching the adjusted
representatives may be taken in the same $T$-coset because both stabilize $b$ with the
same field action. Projective induction from $V_0$ to $V$ gives equal comparison
functions and factor sets by the induction construction above. The common scalars on $C_A(G)$ are
unchanged.

To check blocks, for a matched pair use indices $i=1,2$ on $V,V_0$. If $G\le J\le GV$,
then $J_0=J\cap A_b=T(J\cap V_{0,i})$. Corresponding lower characters of $J\cap V_{0,i}$
induce the same block of $J_0$. The upper characters are their inductions to $J\cap V_i$.
Thus \eqref{eq:traceind} with $J'=J_0$ gives equality of the
induced blocks in $J$.
\end{proof}

We now come to the case of an invariant block of central defect.
For ordinary character correspondences over nilpotent blocks, see
\cite[Corollary~3.3]{Rossi}.
We will use the following correspondence twice. In
Proposition~\ref{prop:central} it allows us to replace a chain
by its image in a quotient. In Lemma~\ref{lem:small} it will pair
the two chains left after cancellation.

\begin{theorem}\label{thm:dgn}
Let $C\le M$ be normal subgroups of $A$, with $M/C$ a $p$-group.
Let $b$ be an $M$-invariant block of $C$ with defect group
$Z\le Z(M)$.  Let $Q$ be a defect group of the unique block of $M$
covering $b$.  Thus $M=CQ$ and $C\cap Q=Z$.  Put
\[
 P=Q/Z,\qquad L=N_C(Q),\qquad A_0=A_b,\qquad H=N_{A_b}(Q).
\]
Let $b'$ be the block of $L$ covered by the Brauer correspondent
in $N_M(Q)$ of the block of $M$ above $b$.

Suppose $M\le X\unlhd A$ and $X\le A_b$.  Put $X'=N_X(Q)$.
There is an $(N_A(Q)\times\cH)_{b,X}$-equivariant bijection
\[
 \Delta_X\colon\Irr(X\mid b)\longrightarrow\Irr(X'\mid b')
\]
preserving character defects and, if $Z\le Z(X)$, the characters
of $Z$ below the corresponding characters.  For $\eta=\Delta_X(\chi)$
one has
\[
 (A_\chi,X,\chi)\sim_X (N_A(Q)_\eta,X',\eta).
\]
The same pair of associated projective representations gives equal
comparison functions for every mixed stabilizer of the two characters,
under the identification of the quotients by $X$ and $X'$.

More precisely, for every $M\le J\le A_b$ there is a block bijection
from the blocks of $J$ over $b$ to the blocks of $H_J=N_J(Q)$ over
$b'$.  Paired block idempotents $B,c$ satisfy
\[
 \Br_Q^J(B^*)=c^*,\qquad c^J=B,
\]
where the star denotes reduction modulo the maximal ideal of $\OO$.
These bijections agree with $\Delta_X$ and with the character
correspondences given by the specified projective representations
on all $X\le J\le A_\chi$.
\end{theorem}

\begin{proof}
Use a sufficiently large splitting $p$-modular system $(F,\OO,k)$
with $\OO$ complete and $k$ finite.  We may take $F$ to be the
completion of a cyclotomic field at the chosen prime. The elements
of $\cH$ act on these coefficients through a finite abelian quotient inducing the full
automorphism group of $k$, since it contains a lift of Frobenius.
We identify blocks with their integral idempotents. The idempotent
of the block of $M$ above $b$ is $b$ itself.  Since $Z$ is the
unique defect group of $b$ in $C$, it is normal in $A_{b^\cH}$.
The Frattini argument for the defect groups of the block of $M$
gives $A_b=CH$.  Also
\[
 N_M(Q)=LQ,\qquad L/Z=C_{C/Z}(P).
\]
Indeed, an element of $C$ normalizes $Q$ exactly when its
commutators with $Q$ lie in $Z$. In particular $Q$ fixes all
blocks of $L$, by the block bijection for the central $p$-quotient
$L/Z$. The idempotent $\Br_Q^M(b^*)$ belongs to $kC_C(Q)$ and
is primitive central in $kN_M(Q)$ by Brauer's first main theorem.
It is therefore primitive central in $kL$ and equals $(b')^*$.
The defect group of $b'$ in $L$ is $Z$.

Write $R=\OO Z$, $i=bb'$ and $T=\OO Lb'$.  A bar on an element
of a group algebra denotes reduction to $k$ followed by passage
to the quotient by $Z$.  For matrices over $R$ this is reduction
modulo the radical of the complete local ring $R$.  We have
\[
 \OO Cb\simeq M_d(R),\qquad T\simeq M_e(R),
\]
where $d,e$ are the degrees of the defect zero characters of
$\bar b,\bar b'$. In fact $\OO Cb$ is free over $R$, being
a summand of a finite free module over a local ring.  Its reduction
is $M_d(k)$.  Lift a diagonal matrix unit to an idempotent $f$.
Left multiplication on $\OO Cbf$ gives an isomorphism after
reduction and hence an isomorphism of the free $R$-modules
$\OO Cb$ and $\operatorname{End}_R(\OO Cbf)$. The same argument applies to $T$.

Let $M\le J\le A_b$ and let $q$ denote passage modulo $Z$.
By Lemma~\ref{lem:brauer}, even if $Z$ is not central in $J$,
\begin{equation}\label{eq:dgn-quot}
 q\Br_Q^J(v)=\Br_P^{J/Z}(qv)\qquad (v\in(kJ)^Q).
\end{equation}

Now $\Br_P(\bar b)=\bar b'$ and $\Br_P(\bar i)=\bar b'\ne0$.
The matrix units of $T$ acting on $iR^d$ identify the latter
with $R^n\otimes_R R^e$ for some $n>0$. In particular the
map $t\mapsto ti$ embeds $T$ in $i\OO C i$, and
\[
 S=C_{i\OO C i}(Ti)\simeq M_n(R),\qquad
 i\OO C i=S\otimes_R T
\]
under multiplication. The same description holds after reduction.

We claim that $p\nmid n$. To see this, let $\tau$ denote the
coefficient of $1$ on $k[C/Z]$ and on its subalgebra $k[L/Z]$.
On each of the two matrix blocks $\bar b$ and $\bar b'$ the
restriction of $\tau$ is a nonzero multiple of the matrix trace.
Indeed $\tau(xy)=\tau(yx)$, and the pairing $(x,y)\mapsto\tau(xy)$
is nondegenerate on each block since it is nondegenerate on the
group algebra and distinct blocks are orthogonal.

Now take an idempotent $f'$ of rank one in $\bar T=M_e(k)$.
Since $P$ fixes $f'$, we have $\Br_P(\bar i f')=\bar b'f'=f'$.
The Brauer map preserves the coefficient of $1$, so
$\tau(\bar i f')=\tau(f')\ne0$. On the other hand, $\bar i f'$
acts on $k^d$ as an idempotent of rank $n$ by the tensor
decomposition above. Hence $n$ is nonzero in $k$.

Let $\theta,\phi$ be the unique irreducible Brauer characters of
$\bar b,\bar b'$. The identity $\Br_P(\bar b)=\bar b'$ identifies
$\phi$ as the Dade--Glauberman--Nagao correspondent of $\theta$.
The normal section $C/Z\le M/Z$ in $A_{b^\cH}/Z$ with defect
group $P$ satisfies \cite[Hypothesis~6.1]{FFZ}. Here the orbit
stabilizer projects to the orbit stabilizer of $\theta$, and the
normalizer of $P$ is the image of $N_{A_{b^\cH}}(Q)$. We take
the pair of modular projective representations giving
\cite[(6.1)]{FFZ}, chosen as in Lemma~6.2 of that paper.
Denote their inflations to $A_b$ and $H$ by $D$ and $D'$,
respectively. By \cite[Definition~2.4]{FFZ} they have the same
factor set on $H$ and their comparison functions agree there for
$a=(h,\gamma)\in\Gamma=(N_A(Q)\times\cH)_b$.
In particular this statement allows $h$ to move $b$.

Use the matrix bases above for the modules of $\theta,\phi$,
writing $V$ and $V'$ for their spaces. The element $x\in H$
stabilizes $\bar i$, and $D(x)$ and $D'(x)$ implement the same
conjugation on $\bar T$.  Therefore on $\bar i V=k^n\otimes_k V'$
there is a unique matrix $\bar u_x$ such that
\[
 D(x)|_{\bar i V}=\bar u_x\otimes D'(x).
\]
Cancellation of factor sets gives $\bar u_{xy}=\bar u_x\bar u_y$.
We have $\bar u_l=1$ for $l\in L$.  Also $\bar u_c=1$ for
$c\in C_{A_0}(M)$.  Indeed $D(c)$ is scalar
and the construction of $D'$ in \cite[p.~25]{FFZ} sends
this scalar to itself by the Brauer map.

For $a=(h,\gamma)\in\Gamma$ let
\[
 \beta_a\Big(\sum_g t_g g\Big)=\sum_g\gamma(t_g)h^{-1}gh.
\]
This right action fixes $i$ and preserves $S$.  Let $\varepsilon_a$
act entrywise on $S=M_n(R)$ by $\beta_a|_R$.  For $x\in H$ we use
$x$ also for $(x,1)$.  Then
$\bar\beta_x(s)=\bar u_x^{-1}s\bar u_x$ on $\bar S$.
Take intertwiners $T_a,T'_a$ for $D,D'$ with the convention
\[
 D(hyh^{-1})^\gamma=\mu_a(y)T_a D(y)T_a^{-1}.
\]
On the group algebra of $C/Z$ this gives
$D(v)^\gamma=T_aD(\bar\beta_a(v))T_a^{-1}$ by linear extension.
In particular $T_a$ maps $\bar i V$ to $(\bar i V)^\gamma$.
Restriction to $\bar T$ shows that this map is
$\bar s_a\otimes T'_a$ for some $\bar s_a\in\operatorname{GL}_n(k)$.
Consequently
\[
 \bar\beta_a(s)=\bar s_a^{-1}\bar\varepsilon_a(s)\bar s_a,\qquad
 \bar\varepsilon_a(\bar u_x)\bar s_a=\bar s_a\bar u_y,
 \qquad y=h^{-1}xh .
\]
The second identity uses equality of the two comparison functions
at $y$.  For a pure $x\in H$ we take $\bar s_x=\bar u_x$.

This is where we use that $p\nmid n$. For each $a$ we can
lift $\bar s_a$ to a unique $s_a\in S^\times$ satisfying
\[
 \beta_a(s)=s_a^{-1}\varepsilon_a(s)s_a,\qquad
 s_a\bmod J(R)=\bar s_a,\qquad
 \det(s_a)=[\det(\bar s_a)],
\]
where brackets denote the Teichm\"uller lift.  Indeed,
$\beta_a\varepsilon_a^{-1}$ is an $R$-linear automorphism of a
matrix algebra over a local ring and hence inner, as is seen by
choosing a basis adapted to the images of the matrix units.
An implementing matrix is unique up to scalar.  First correct
its reduction by a scalar and then its determinant by an element
of $1+J(R)$. The latter correction is unique by Hensel's lemma
since $p\nmid n$.

Write $u_x=s_x$ for $x\in H$.  Products of normalized matrices,
with the indicated entrywise actions, still have Teichm\"uller
determinant.  Since $\varepsilon_y$ acts trivially modulo $J(R)$
for $y\in H$, uniqueness applied to $xt$ and to $xa=ay$ gives
\begin{equation}\label{eq:dgn-lift}
 \varepsilon_t(u_x)u_t=u_{xt},\qquad
 \varepsilon_a(u_x)s_a=\varepsilon_y(s_a)u_y
 \quad(x,t\in H,\ y=h^{-1}xh).
\end{equation}
Indeed, in the second equality the two products implement the
same action and have equal reductions by the calculation over $k$.
Notice that we do not need a product formula for two arbitrary
mixed elements.
For $l\in L$ and $c\in C_{A_0}(M)$ the actions on $S$ are trivial,
so $u_l=u_c=i$.

Set $S_0=M_n(\OO)\subseteq S$ and $j=E_{11}\in S_0$.
The first identity of \eqref{eq:dgn-lift} makes
$\kappa(x)=xi u_x^{-1}$ a homomorphism from $H$ to
$(i\OO A_0 i)^\times$.  Direct multiplication gives
\[
 \kappa(l)=li,\qquad
 \kappa(x)^{-1}s\kappa(x)=\varepsilon_x(s)\quad(s\in S).
\]
In particular $\kappa(x)$ centralizes $S_0$.  For $M\le J\le A_0$
put $\mathcal B=\OO Jb$.  Linear extension and compression give
isomorphisms
\[
 \OO H_Jb'\xrightarrow{\ \kappa\ }C_{i\mathcal B i}(S_0)
 \xrightarrow{\ v\mapsto jvj\ }j\mathcal B j .
\]
In fact $J=CH_J$, and in the component of $xC$ for $x\in H_J$
the algebra $i\mathcal B i$ has space $(i\OO C i)\kappa(x)$.
Its elements commuting with $S_0$ form $(Ti)\kappa(x)$, precisely
the image of $Tx$.  For the second isomorphism the inverse sends
$w$ to $\sum_r E_{r1}wE_{1r}$. The idempotent $j$ is full already
in $\OO Cb$, since it projects onto a free summand of rank $e>0$.
Thus the isomorphisms match blocks and ordinary irreducible
characters.  Paired blocks satisfy $Bi=\kappa(c)$ by injectivity
of compression on the indicated centralizer.

On a module affording $\chi$ the local module is its $j$-image
with action through $\kappa$.  Since $j$ has rank $e$ in $M_d(R)$,
the degree ratio is $d/e$ on every simple module, as follows by
restriction to $M_d(FZ)$.  Its $p$-part is $|C:L|_p=|J:H_J|_p$.
This proves defect preservation.  Also $\kappa(z)=zi$ for $z\in Z$,
which gives the asserted central character property.

Let us see which blocks correspond under this construction.
On a simple module of $J/Z$ afforded by $D\otimes E$, where $E$
is a projective representation of $J/C$ cancelling the factor set,
the reduced corner gives $D'\otimes E$ on $H_J/Z$.  Indeed on the
$\bar i$-image the factor $\bar u_x$ in $D(x)$ cancels against
$\bar u_x^{-1}$ in $\kappa(x)$ and $\bar j$ selects one coordinate.
Thus the resulting bijection on these simple modules is exactly
the one used in \cite[Theorem~6.3]{FFZ}, defined on p.~7 of that
paper just before Theorem~2.2.

Decompose $\bar B$ into primitive central idempotents $f$ in
$k[J/Z]$.  Since $Bi=\kappa(c)$, the action of $\bar B$ on each
simple module above $\theta$ agrees with that of $\bar c$ on its
correspondent.  Hence $\bar c$ is the sum of the corresponding
idempotents $f'$. The proof of \cite[Theorem~6.3, p.~27]{FFZ}
gives $\Br_P^{J/Z}(f)=f'$ for each summand.  By \eqref{eq:dgn-quot},
\[
 q\Br_Q^J(B^*)=\Br_P^{J/Z}(\bar B)=\bar c.
\]
Both $\Br_Q^J(B^*)$ and $c^*$ are central idempotents of $kH_J$.
The kernel of $q$ there is nilpotent since $Z$ is a normal
$p$-subgroup.  Thus these idempotents coincide. This argument
allows $\bar B$ to split when $Z$ is noncentral in $J$.
Lemma~\ref{lem:brauer} now gives $c^J=B$.

It remains to check the action of the automorphisms and the
conditions on character triples.
For $a=(h,\gamma)\in\Gamma$ and $y=h^{-1}xh$, the second identity
of \eqref{eq:dgn-lift} gives
\[
 \beta_a(\kappa(x))=s_a^{-1}\kappa(y)s_a,\qquad
 \beta_a(j)=s_a^{-1}js_a .
\]
Here we used $\kappa(y)\varepsilon_y(s_a)=s_a\kappa(y)$.
The two identities show that transport of a module and passage
to the corner commute up to the change of basis given by $s_a$
on its $i$-image. This proves the asserted mixed equivariance.

Let $\eta=\Delta_X(\chi)$.  We have $A_\chi\le A_0$ since $X$
fixes $b$.  A mixed element normalizing $Q$ and fixing $\eta$
fixes $b'$ and hence $b$, since distinct translates of $b$ have
orthogonal Brauer images.  Thus $H_\chi=N_A(Q)_\eta$ and
$A_\chi=XH_\chi$.  For the same reason, any mixed element fixing
$\chi$ can be adjusted by $C$ to normalize $Q$, since the defect
groups of Galois conjugate blocks of $M$ coincide.

Take a projective representation $\PP$ associated with $\chi$ on
$A_\chi$, on a space $V_0$, and write $\pi$ for its linear extension.
For $x\in H_\chi$ put
\[
 \PP'(x)=\pi(\kappa(x))|_{\pi(j)V_0}.
\]
Since $\kappa(x)\in F[C]x$, multiplication of homogeneous elements
under $\pi$ introduces exactly the factor set of $\PP$ on $A_\chi/X$.
Thus $\PP'$ is associated with $\eta$ and has the same factor set.
For $c\in C_{A_\chi}(X)$ we have $u_c=i$, so compression preserves
the scalar of $\PP(c)$.  Each of the two character blocks has a
defect group containing $Q$ by defect intersection and conjugacy.
Its centralizer in $A_\chi$ therefore lies in $H_\chi$.

Let $a=(h,\gamma)\in\Gamma$ fix $\chi$.  With $x\in H_\chi$,
$y=h^{-1}xh$, choose an intertwiner $T_0$ for $\PP$ so that
\[
 \pi(v)^\gamma=\mu_a(y)T_0\pi(\beta_a(v))T_0^{-1}
 \qquad(v\in F[X]x).
\]
On $\pi(i)V_0$ set $U=T_0\pi(s_a)^{-1}$, with the inverse taken
on that image.  Applying the identity first to $j$ in degree one
and then to $\kappa(x)$ gives
\[
 U\pi(j)U^{-1}=\pi(j)^\gamma,\qquad
 \pi(\kappa(x))^\gamma=\mu_a(y)U\pi(\kappa(y))U^{-1}.
\]
Restriction to the $j$-image gives the required equality of
comparison functions.  Finally compression of any tensor product
of $\PP|_J$ with a projective representation of $J/X$ cancelling
its factor set replaces $\PP|_J$ by $\PP'|_{H_J}$, leaving the other
factor unchanged. This follows again from $\kappa(x)\in F[C]x$
and identifies all intermediate correspondences with the ones
already proved to respect blocks.

The calculation may be made after scalar extension to an algebraic
closure of the local field, extending each field automorphism there.
The root of unity factor set linearizes $\PP'$ on a finite central
extension.  A change of basis therefore realizes it over $\Qab$.
A basis change by $D_0$ replaces the intertwiner by
$(D_0^\gamma)^{-1}UD_0$ and preserves the comparison functions.
This proves all assertions for the same pair.
\end{proof}

We now apply Theorem~\ref{thm:dgn}. There are two difficulties
in passing from $G$ to $G/N$. The stabilizer of a chain need not
contain $N$, and even if it does, the character of the stabilizer
need not have $N$ in its kernel. We will first enlarge the
stabilizer and then pass to a central extension of $G/N$.

\begin{proposition}\label{prop:central}
Let $G\unlhd A$, let $Z=O_p(G)\leq Z(G)$, and let
$Z\leq N\leq G$ with $N\unlhd A$ and $N\nleq Z(G)$.
Suppose that a block $B$ of $G$ with defect group $D>Z$ covers
a $G$-invariant block $b$ of $N$ with defect group $Z$.
Assume Conjecture~\ref{conj:gctc} for every $X$ with
$\mathcal S_p(X)\subseteq\mathcal S_p(G)$ and
$m(X)<m(G)$, in every finite ambient group.
Then Conjecture~\ref{conj:gctc} holds for $B$ with initial term $Z$.
\end{proposition}

\begin{proof}
We follow \cite[Section~5.2]{Rossi}. In checking the block
condition we will have to consider intermediate groups in
which $Z$ is normal but need not be central.

Write $\pi\colon G\longrightarrow G/N$ for the quotient map, and put
$\overline G=G/N$. Since $b$ is $G$-invariant, it is the only block of
$N$ covered by $B$. Thus $(A\times\cH)_B\leq(A\times\cH)_b$.
We use the same letters for block idempotents and their reductions to
the residue field $k$, indicating the coefficient ring when needed.

For a $p$-subgroup $\overline Q$ of $\overline G$ let
$M=\pi^{-1}(\overline Q)$. The unique block of $M$ covering $b$
has idempotent $b$. Its defect groups $Q$ satisfy
$M=NQ$ and $N\cap Q=Z$, by the covering block theorem for a
$p$-group quotient and the defect intersection theorem
\cite[Ch.~9]{Nav}. In particular they form one $N$-conjugacy class.
We call such a $Q$ a lift of $\overline Q$ in this proof.
If $\overline\sigma$ is a normal chain starting at $1$ and ending at
$\overline Q$, choose such a lift and put
\[
 Q_i=Q\cap\pi^{-1}(\overline Q_i)
 \qquad(\overline Q_i\in\overline\sigma).
\]
These groups form a normal chain $\sigma$ starting at $Z$, of the
same length. Each $Q_i$ is a lift, since $\Br_{Q_i}(b)\ne0$
and its order is $|Z||\overline Q_i|$. Conversely, a chain starting
at $Z$ whose last term is a lift is recovered from its image by this
formula. In particular there is just one $N$-orbit of lifted chains
above $\overline\sigma$.

Every pair $(\sigma,\psi)$ for $B$ occurs among these chains.
Indeed, for $Q$ the last term and $c=\bl(\psi)$, we have
$Q\unlhd G_\sigma$ and $C_G(Q)\leq G_\sigma$.
Consequently $c\Br_Q(B)=c$. Now $Bb=B$ gives $c\Br_Q(b)=c$.
In particular $\Br_{Q\cap N}(b)\ne0$, whence $Q\cap N=Z$.
The order formula above shows that $Q$ is a lift.

Fix a lifted chain and set $Y=NG_\sigma$. The uniqueness up to
$N$-conjugacy gives
\[
 Y=\pi^{-1}(\overline G_{\overline\sigma}),
 \qquad N_Y(Q)=G_\sigma.
\]
Indeed, after adjusting a lift of a chain stabilizer by an element of
$N$ we can make it normalize $Q$, and then it normalizes each $Q_i$.
The same argument works for elements of $A$ preserving $b$ up to
Galois conjugacy, since Galois conjugation preserves defect groups
\cite[Theorem~2.1]{Nav04}.
In the ambient group $NA_\sigma$ both $M=NQ$ and $Y$ are normal
and $N_{NA_\sigma}(Q)=A_\sigma$. Apply Theorem~\ref{thm:dgn}
with lower normal subgroup $N$, intermediate group $Y$ and local
group $G_\sigma$. It identifies the characters $\chi$ of $Y$ over
$b$ with the characters $\psi$ of $G_\sigma$ over the local
correspondent of $b$. The condition $c\Br_Q(b)=c$ puts our
characters on this local side, since $\Br_Q(b)$ is precisely the
local block idempotent in $kN_N(Q)$. The correspondence preserves defect
and the character of $Z$, and $\bl(\psi)^Y=\bl(\chi)$.
A defect group of $\bl(\chi)$ can be chosen to contain $Q$,
by intersection with $M$. Thus $\bl(\chi)^G$ is defined and is
$\bl(\psi)^G$.

Choose the local maps on representatives of the
$(A\times\cH)_b$-orbits of lifted chains and transport them.
The stabilizer equivariance in Theorem~\ref{thm:dgn} makes this
choice consistent. Changing the lift by $N$ acts by inner
automorphisms on $Y$. We have therefore replaced our $G$-orbits by
the $G$-orbits of
\begin{equation}\label{eq:central-projected}
 (\overline\sigma,\chi),\qquad
 \chi\in\Irr(Y\mid b),\qquad
 \bl(\chi)^G=B,\qquad d(\chi)=d .
\end{equation}
Here $G$ acts on chains through $\overline G$.
The replacement is $(A\times\cH)_B$-equivariant.

Let us check what happens to the character triples in this passage.
For corresponding pairs one has
$A_{\overline\sigma,\chi}=NA_{\sigma,\psi}$.
Indeed a stabilizer of $\chi$ fixes $b$, and we can adjust its
action on the lift by $N$ as above. For mixed stabilizers the same
adjustment works with the Galois component unchanged.
The projective representations in Theorem~\ref{thm:dgn} compare the two triples
over $Y$. For $G\leq J\leq GA_{\sigma,\psi}$ apply their block
condition at $J\cap NA_{\sigma,\psi}$ and then induce to $J$.
This induction is defined since the relevant blocks over $b$ have
a defect group containing $Q$ and
$C_J(Q)\leq J\cap A_{\sigma,\psi}$. For the latter inclusion use
$C_J(Q)\leq A_\sigma$ and
$GA_{\sigma,\psi}\cap A_\sigma=A_{\sigma,\psi}$.
The central scalar condition restricts to $C_{GA_{\sigma,\psi}}(G)$.
The quotient identification is
$NA_{\sigma,\psi}/Y\simeq GA_{\sigma,\psi}/G$.
Thus the same projective representations and comparison functions
give the comparison over $G$. It suffices by transitivity to match the
pairs in~\eqref{eq:central-projected}.

Fix $\lambda\in\Irr(Z)$. Let $\bar b$ be the defect zero block of $N/Z$ dominated by
$b$ \cite[Theorem~9.12]{Nav}. There is a unique $\theta\in\Irr(b)$
over $\lambda$, with $\theta(1)_p=|N:Z|_p$. Its reduction affords
the simple module of $\bar b$.
In particular $\theta$ is $G$-invariant. Indeed, the identification
$\OO Nb\simeq M_{\theta(1)}(\OO Z)$ from the proof of
Theorem~\ref{thm:dgn} specializes at $\lambda$ to a full matrix
algebra over $\OO$ whose reduction is the matrix algebra of the
same defect zero block.

Set $T=A_\theta$ and $\Gamma=(A\times\cH)_\theta$.
Choose a projective representation $P$ of $T$ associated with
$\theta$ and having factor set $\alpha$ inflated from $T/N$.
For $s=(a,\gamma)\in\Gamma$ one has $aTa^{-1}=T$.
Write
\[
 P(axa^{-1})^\gamma
   =\mu_s(x)V_s^{-1}P(x)V_s\qquad(x\in T).
\]
By Section~\ref{sec:prelim} we can take $P$ over $\Qab$ with
the values of $\alpha$ and the $\mu_s$ in roots of unity.
The entries of the finitely many matrices $P(x)$ lie in a
common cyclotomic field. By uniqueness, $\mu_s$ depends only on
$a$ and the restriction of $\gamma$ to this field. Hence all the
values of $\alpha$ and the $\mu_s$ lie in a single finite cyclic
group $S$ of roots of unity.

Write $\widehat T=T\times S$ with multiplication
$(x,z)(y,w)=(xy,zw\alpha(x,y))$, put
$N_0=\{(n,1)\mid n\in N\}$, and use
$\widehat J$ for the inverse image of $J\leq T$.
Set $\widetilde J=\widehat J/N_0$ for $N\leq J\leq T$.
Write $q\colon\widehat T\to\widetilde T$ for the quotient map.
The representation $L(x,z)=zP(x)$ is ordinary.
For $s=(a,\gamma)\in\Gamma$ define
\begin{equation}\label{eq:central-f}
 f_s(x,z)=\bigl(axa^{-1},\gamma^{-1}(z\mu_s(x)^{-1})\bigr).
\end{equation}
This is an automorphism of $\widehat T$ preserving $N_0$ and
$\widehat G$, and $L(f_s(h))^\gamma=V_s^{-1}L(h)V_s$.
Indeed comparing products in the equation for $P$ gives
\[
 \alpha(axa^{-1},aya^{-1})^\gamma
   =\mu_s(x)\mu_s(y)\mu_s(xy)^{-1}\alpha(x,y).
\]
For $t=(u,\delta)\in\Gamma$, uniqueness of the normalized comparison
function gives $\mu_{st}(x)=\mu_s(uxu^{-1})^\delta\mu_t(x)$.
Thus $f_{st}=f_s f_t$, with composition of maps on the right hand
side. For $a\in T$, $f_{(a,1)}$ is conjugation by $(a,1)$, as follows
from projective multiplication. Denote the induced automorphisms
of $\widetilde T$ by $\widetilde f_s$ and put
\[
 F=\{\widetilde f_s\mid s\in\Gamma\},\qquad
 E=\widetilde T\rtimes F .
\]
Then $E$ is finite, $\widetilde G\unlhd E$ and
$S\leq Z(\widetilde G)$, identifying $S$ with $q(1,S)$.

For $c\in C_T(N)$ the matrix $P(c)$ is scalar. If $x\in C_T(c)$,
the commutator of their lifts belongs to $S$ and is killed by $L$,
hence is trivial. In particular all lifts of $Z(G)$ are central
in $\widehat G$. It follows that
\[
 m(\widetilde G)\leq |G:NZ(G)|<m(G),\qquad
 \mathcal S_p(\widetilde G)\subseteq\mathcal S_p(G).
\]
The second assertion uses the cyclic kernel of
$\widetilde G\to G/N$. The bound does not involve the size of $E$.

Write $\nu(z)=z$ on $S$. For each $N\leq J\leq T$ we have a bijection
$\Irr(J\mid\theta)\to\Irr(\widetilde J\mid\nu^{-1})$ given by
\begin{equation}\label{eq:central-tensor}
 \widehat\xi=(\operatorname{tr} L)_{\widehat J}
                 (\widetilde\xi\circ q).
\end{equation}
Here $\widehat\xi$ is inflated from $J$. This follows by taking the
multiplicity space for the restriction to $N_0$. The stated central
character is exactly the condition that $S$ act trivially in the
tensor product. Equation~\eqref{eq:central-f} gives
$\widetilde{\xi^{a,\gamma}}=
 \widetilde\xi^{\widetilde f_s,\gamma}$ for $s=(a,\gamma)\in\Gamma$,
with corresponding conjugation of the domain. The defects satisfy
\[
 d(\widetilde\xi)=d(\xi)-v_p(|Z|)+v_p(|S|).
\]

We verify block compatibility. Put $Z_0=\{(z,1)\mid z\in Z\}$.
Choose a stable lattice for $L$ and write $L_k$ for its reduction.
The restriction of $L_k$ to $N_0$ factors through $N_0/Z_0$ and is
the simple module described above. With $b$ also denoting the image
of the corresponding idempotent of $kN_0$, there is an isomorphism
\begin{equation}\label{eq:central-algebra}
 k[\widehat J/Z_0]b
   \longrightarrow \operatorname{End}_k(L_k)\otimes_k k\widetilde J,
 \qquad (hZ_0)b\longmapsto L_k(h)\otimes q(h).
\end{equation}
Here $\operatorname{End}_k(L_k)$ means the endomorphism algebra
of the representation space. On the identity component the map is
the matrix representation of the defect zero block. Multiplication
by a representative of each $N_0$-coset gives the isomorphism on
that component. This also proves compatibility with projections
onto the group algebras of subgroups containing $N_0$.

Let $e$ be a block idempotent of $kJ$ and let
$r:k\widehat J\to kJ$ be the projection modulo $S$. By
Lemma~\ref{lem:centralquot} there is a unique block idempotent
$\hat e$ of $k\widehat J$ over $1_{S_{p'}}$ with $r(\hat e)=e$.
The image of $b\hat e$ in \eqref{eq:central-algebra} is central
and thus of the form $1\otimes w_e$ with
$w_e\in Z(k\widetilde J)$. For $N\le J_i\le J$ and
$\xi_i\in\Irr(J_i\mid\theta)$ we get
\begin{equation}\label{eq:central-idempotent}
 \omega_{\xi_i}(\pr_{J_i}e)
 =\omega_{\widehat\xi_i}(\pr_{\widehat J_i}\hat e)
 =\omega_{\widetilde\xi_i}(\pr_{\widetilde J_i}w_e).
\end{equation}
The first equality follows by inflation, since $\widehat J_i$
is the full inverse image of $J_i$. For the second, notice that
$\widehat J_i$ is a union of $N_0$-cosets. Hence projection
onto $k\widehat J_i$ commutes with multiplication by $b$ and
with passage modulo $Z_0$. The image of $b\pr_{\widehat J_i}\hat e$
is therefore $1\otimes\pr_{\widetilde J_i}w_e$. Now reduce a
tensor product lattice in \eqref{eq:central-tensor} and evaluate
on a simple composition factor. This proves the second equality.

Suppose the two blocks induced to $\widetilde J$ coincide.
Then the right hand side of \eqref{eq:central-idempotent}
is the same for $i=1,2$. If both inductions to $J$ are defined,
the resulting central characters agree on every block idempotent
of $kJ$. Hence $\bl(\xi_1)^J=\bl(\xi_2)^J$.

For $J\leq G$, $Z_0$ is central, so passage to its quotient gives
a bijection on blocks. Thus~\eqref{eq:central-algebra} and the
central quotient by $S$ identify the blocks of $J$ covering $b$
with the blocks of $\widetilde J$ over $\nu^{-1}|_{S_{p'}}$.
Indeed the $S_{p'}$-action on the matrix factor is given by $\nu$
in the representation, so the trivial $S_{p'}$-character upstairs
requires the inverse one on the other factor. The central $p$-parts
do not split blocks. Each such block of $\widetilde J$ contains
characters over $\nu^{-1}$, since its integral block algebra is a
nonzero free module over the local ring $\OO S_p$. In particular
the bijection of blocks agrees with~\eqref{eq:central-tensor}.
Denote the image of $B$ by $\widetilde B$. Applying the character
identity following~\eqref{eq:central-tensor} to a character of
$\widetilde B$ over $\nu^{-1}$ shows that
$(\widetilde f_s,\gamma)$ fixes $\widetilde B$ whenever
$s=(a,\gamma)\in\Gamma\cap(A\times\cH)_B$.

Apply Lemma~\ref{lem:centralquot} with $X=\widetilde G$, $W=S$
and $U=S_p$. The chains $\overline\sigma$ starting at $1$ in
$\overline G$ correspond to the chains $\widetilde\sigma$ starting
at $S_p$, and $\widetilde G_{\widetilde\sigma}=\widetilde Y$.
For $\chi\in\Irr(Y\mid\theta)$ we have
\[
 \bl(\chi)^G=B
  \quad\Longleftrightarrow\quad
 \bl(\widetilde\chi)^{\widetilde G}=\widetilde B .
\]
Indeed both inductions are defined. On the left a defect group
can be chosen to contain $Q$, and on the right we have a chain
stabilizer. Apply \eqref{eq:central-idempotent} with $J=G$,
$J_i=Y$ and $e=B$. By construction $w_B=\widetilde B$, so that
the two tests for block induction give the same value.
We have thus identified the $\lambda$-part of
\eqref{eq:central-projected} modulo $G$ with the $\nu^{-1}$-part
for $\widetilde B$ modulo $\widetilde G$. This identification
intertwines $s\in\Gamma\cap(A\times\cH)_B$ with
$((1,\widetilde f_s),\gamma)$.

If the original set is nonempty, $d>v_p(|Z|)$ by
\cite[Lemma~2.4]{Rossi}. Consequently the new defect is greater
than $v_p(|S|)$, so the defect groups of $\widetilde B$ strictly
contain $S_p$. Apply the induction hypothesis to $\widetilde G\unlhd E$
and $\widetilde B$. The common central scalars on $S$ show that the
matching restricts to the specified central character. This gives
the required equivariant matching on the $\lambda$-part.

It remains to transfer the projective representations to the original groups.
For two matched representatives write $Y_i=NG_{\sigma_i}$,
$T_i=A_{\overline\sigma_i,\chi_i}\leq T$ and
$E_i=E_{\widetilde\sigma_i,\widetilde\chi_i}$.
Indeed, $\chi_i$ restricts to a multiple of $\theta$ on $N$,
so $T_i\le T$.
Ordinary conjugation by lifts gives
$E_i\cap\widetilde T=\widetilde T_i$.
From $\widetilde G E_1=\widetilde G E_2$ we obtain
$GT_1=GT_2$, say $W$. Let $R_i$ be the projective representations on $E_i$
given by Conjecture~\ref{conj:gctc} for $\widetilde G\unlhd E$. On $\widehat T_i$ use
\[
 h\longmapsto L(h)\otimes R_i(q(h)).
\]
This factors through $T_i$ since the scalars on $S$ cancel. More
explicitly the descended matrix at $x$ is
$P(x)\otimes R_i(q(x,1))$. The factor sets agree on $W/G$ by
restriction from the common quotient upstairs, and
\eqref{eq:central-tensor} gives the correct representations on $Y_i$.
For $c\in C_W(G)$ its lifts centralize $\widehat G$, as proved
above, so the two scalar functions agree.

For $G\leq J\leq W$ put $J_i=J\cap T_i$. The two correspondences
on $J_i$ and $\widetilde J_i$ commute with
\eqref{eq:central-tensor}, since the extra inverse factor set
representation of $J/G$ is the same in both tensor products.
By the block condition for the $R_i$, the two blocks induced
to $\widetilde J$ coincide. On the original side every character under
consideration on $J_i$ covers the block $b$ of $NQ_i$, where
$Q_i$ now denotes the last term of $\sigma_i$. Thus a defect group
can be chosen to contain $Q_i$. Since
$C_J(Q_i)\leq J\cap T_i$, induction to $J$ is defined.
Equation~\eqref{eq:central-idempotent} now gives equality of
the induced blocks in $J$.

Finally consider mixed stabilizing lifts $s_i=(a_i,\gamma)$ of
the same coset modulo $G$ for the two projected pairs. Both fix
$\theta$, so take $s=(a,\gamma)\in\Gamma$ with $a_i=g_i a$,
$g_i\in G$. In $E$ use the elements
\[
 e_i=\bigl(q(g_i,1),\widetilde f_s\bigr).
\]
They have the same coset modulo $\widetilde G$, and conjugation by
$e_i$ on $\widetilde T$ is $\widetilde f_{s_i}$. Thus
$(e_i,\gamma)$ stabilizes the respective small pair. For $h\in
\widehat T_i$ the transformed tensor is
$L(f_{s_i}(h))^\gamma\otimes
 R_i(e_i q(h)e_i^{-1})^\gamma$.
Its first factor is similar to $L(h)$ by a fixed intertwiner.
The comparison function of the descended representation is therefore
exactly the restriction of that for $R_i$ at $(e_i,\gamma)$.
These restrictions agree since the lifts $e_i$ have a common coset.
This verifies the mixed condition for the very same matrices.

Compose with the local comparisons at the beginning of the proof.
Taking representatives of the $(A\times\cH)_B$-orbits on
$\Irr(Z)$ and transporting the resulting matchings completes the
proof, since the stabilizer of $\lambda$ in this group is
$\Gamma\cap(A\times\cH)_B$.
\end{proof}

\subsection{Central products and cancellation of chains}\label{sec:components}

We now consider the components in one orbit. Let us first look
at a direct product.
Projecting a chain of products onto the factors and deleting
repetitions gives a chain in each factor. To recover the original
chain, we also have to know at which steps each factor changes.
This is precisely the information recorded by the lattice paths
in \cite[Section~7]{Sp}.
We then have to check the comparison functions when the factors
are permuted and when we pass to a central quotient.

\begin{proposition}\label{prop:product}
Let $S$ be a nonabelian simple group, let $X$ be its universal covering
group and put $U=X^r$, where $r\geq 1$. Suppose that
Conjecture~\ref{conj:gctc} holds for every perfect central extension of $S$.
Let $C\leq Z(U)$ and $K=U/C$. Let $b$ be a block of $K$ whose
corresponding block of $U$ is $b_1\otimes\cdots\otimes b_r$, where
every $b_j$ has noncentral defect groups in $X$. Then
Conjecture~\ref{conj:gctc} holds for $b$ with initial subgroup
$O_p(K)=Z(K)_p$ in every finite ambient group in which $K$ is normal.
\end{proposition}

\begin{proof}
Write $Z_0=O_p(X)=Z(X)_p$. The group $U$ is the universal central
extension of $S^r$. Indeed, in any central extension the lifts from
the universal covers of two distinct factors commute, since their
commutators are central and the covers are perfect. This gives existence
and uniqueness of the map from $U$. Also, for every $D\leq Z(U)$ we have
$Z(U/D)=Z(U)/D$. An element centralizing $U$ modulo $D$ defines a
homomorphism from $U$ into $D$ by commutation, and this homomorphism is
trivial. It follows that $O_p(U/D)=Z(U/D)_p$. Each automorphism of
$K$ lifts uniquely to $U$ by applying universality to its action on
$S^r$ and using perfectness to identify the two maps from $U$ to $K$.
Thus
\[
 \Aut(U)=\Aut(X)\wr\mathfrak S_r,\qquad
 \Aut(K)\simeq\Aut(U)_C .
\]
We first construct the matching for $K\rtimes\Aut(K)$.

By Lemma~\ref{lem:centralquot}, chains in $K$ starting at $O_p(K)$
lift to chains in $U$ starting at $Z_0^r$. Each term lifts to the unique
Sylow $p$-subgroup of its full inverse image. In particular this works
even when $C$ has a nontrivial $p'$-part. The correspondence preserves
normality, and the characters on the lifted chain stabilizers are
precisely those trivial on $C$. Their defects increase by $v_p(|C|)$.
We work on the lifted chains.

We call a subgroup of $U$ a product if it is the product of
its coordinate projections. By repeated application of
\cite[Lemma~7.3(a)]{Sp}, every term of a radical chain is a
product. The involution of Lemma~\ref{lem:radical}
on nonradical chains preserves the set of chains consisting
entirely of products. Indeed the stabilizer in $U$ of each
prefix of such a chain is a product, and so is its $p$-core.
The involution therefore pairs off the normal chains having
at least one term which is not a product. It preserves the full
chain stabilizer, so we keep the character and take the same
projective representation on both sides. By equivariance this
matching descends to $K$.

For each block of $X$ with noncentral defect, consider all pairs
consisting of a normal chain starting at $Z_0$ and a character of its
stabilizer inducing that block in the sense of block induction.
Separate these pairs according to their central character
$\lambda_j\in\Irr(Z(X))$. Put $D_j=\ker\lambda_j$.
Apply the hypothesis directly to $X/D_j$ in
\[
 (X\rtimes\Aut(X)_{D_j})/D_j
\]
with initial subgroup $Z_0D_j/D_j$. The block and the chain characters
in this fibre correspond by Lemma~\ref{lem:centralquot}, and the defect
groups remain noncentral. The common scalar condition on the centre
ensures that the matching on the quotient preserves the prescribed
central character. Lifting the matched pairs to $X$ therefore gives a
matching of $X$-orbits in this fibre preserving character defect.
We retain the projective representations on $X/D_j$ for later use.

Make these choices for representatives of the
$\Aut(X)\times\cH$-orbits of the data consisting of a block and a
central character, for every character defect, and transport them.
An element stabilizing the data preserves $D_j$, since Galois
conjugation does not change a kernel. Equivariance in the hypothesis
therefore makes the transported matchings well defined. We call the
two matched $X$-orbits a local pair, with even and odd endpoints.

In a chain of products, projecting onto each coordinate and suppressing
repetitions gives strict local chains. Normality is equivalent to
normality of all these chains. The stabilizer in $U$ is the product
of their stabilizers, so its characters are tensor products and
character defects add. The induced block is the product of the
induced blocks. This follows, for example, by taking the Brauer map
at the last term on the tensor product of block idempotents.
Consequently a $U$-orbit of pairs on chains of products is determined by
one local pair in each coordinate, a choice of endpoint in each pair,
and a path recording when the coordinates change.

In coordinate $j$ denote the even length by $a_j$ and the odd
length by $b'_j$.
For $k_j\in\{a_j,b'_j\}$ the paths run from $0$ to $k=(k_j)_j$ with
steps in $\{0,1\}^r\setminus\{0\}$. Their length is the number of
steps, which is the length of the original chain.
Let $Y$ be the Young subgroup of $\mathfrak S_r$ preserving the
pairs $(a_j,b'_j)$. By \cite[Proposition~7.10]{Sp}
there is a $Y$-equivariant bijection between the even and odd
paths with all the indicated endpoints allowed. Choose one such bijection for each multiset of length pairs
and transport by relabelling. Its $Y$-equivariance makes this
independent of the relabelling. In particular it depends only on the
length data, even when Galois conjugation moves the local pairs.

Keep the local pairs and use this bijection to replace the path,
taking the endpoints prescribed by the new path. This gives an
$\Aut(U)\times\cH$-equivariant matching on the union of the indicated
block fibres. It preserves the induced block, character defect and
the total central character $\lambda=\bigotimes_j\lambda_j$.
Thus it restricts to characters trivial on $C$ and to the required
block, with equivariance under the appropriate stabilizer. Moreover,
the two paths have exactly the same stabilizer in $Y$. In particular
two coordinates of the same length type have identical columns on
one path if and only if they do on the other, by considering their
transposition.

Let us construct the projective representations for two matched
orbits. Put
\[
 W_0=\prod_j D_j,\qquad W=\ker\lambda,\qquad
 V_0=U/W_0,\qquad V=U/W .
\]
Both $C$ and $W_0$ are contained in $W$. We first work independently
of $C$ in the holomorph of $U$, taking the quotient by $W_0$ on the
subgroups under consideration. Ordinary stabilizers preserve
$\lambda$. A mixed stabilizer satisfies $\lambda^{a,\gamma}=\lambda$,
so $a$ normalizes $W$ and carries the coordinate kernels to the
corresponding coordinate kernels. Thus it normalizes $W_0$ as well.

Let $o$ range over the $\Aut(X)$-orbits of local pairs. In each
$\cH$-orbit of these labels choose a base label $*$ and choose
$\tau_o\in\cH$ with $*^{\tau_o}=o$. Choose representatives
$x_{*,+},x_{*,-}$ of the two endpoints of one local pair at $*$
and associated projective representations $\PP_{*,+},\PP_{*,-}$
on the local quotient as above. Use
\[
 x_{o,\epsilon}=x_{*,\epsilon}^{\tau_o},\qquad
 \PP_{o,\epsilon}=\PP_{*,\epsilon}^{\tau_o}
 \quad(\epsilon\in\{+,-\}).
\]
Independent coordinate automorphisms put the local pairs in this
form. We transport $C$, the block and both kernels $W_0,W$ at the same time.
Representatives of their endpoints can then be chosen
independently within the two $U$-orbits. All the constructions can
be transported back by the inverse automorphisms. This is why we
impose the condition of preserving $C$ only later.

Partition the coordinates into sets $J$ by equality of the label $o$
and of the path column. This partition is the same on both sides by
the transposition test above. On each side the endpoint sign is
constant within $J$, since a column sum specifies the parity of the
local length. The ordinary stabilizer on that side is the product,
over $J$, of the wreath products of the local endpoint stabilizers
with $\mathfrak S_J$. Indeed an automorphism carrying one endpoint
to another must carry its matched local pair to the other local pair,
and the times of change must coincide. Conversely the chosen
representatives are identical within each $J$.

On such a factor use the representation
\[
 ((h_j)_{j\in J},\pi)\longmapsto
 \left(\bigotimes_{j\in J}\PP_{o,\epsilon}(h_j)\right)T_\pi ,
\]
where $T_\pi$ permutes tensor positions, and tensor these
representations over $J$. Compare \cite[Lemma~2.6 and Theorem~2.7]{NSV}
for tensor products and permutations of $\cH$-triples.
Denote the results by $\PP_i$ on $H_i$
for $i=1,2$, in the quotient by $W_0$. The common ambient group
$L=V_0H_1=V_0H_2$ results from the common local stabilizers modulo
the base groups. Multiplication of the displayed matrices gives
the product of the local factors on $h_j$ and $k_{\pi^{-1}(j)}$
for a second element with base entries $k_j$. Thus the two factor
sets agree on $Q=L/V_0$. An element of $C_L(V_0)$ fixes the simple
factors individually and centralizes each local base group, so the
central scalars agree too.

A mixed stabilizer carries a set $J$ of label $o$ to a set $J'$
of label $o'=o^\gamma$. The endpoint sign on each side is preserved
in this transport. First keep its permutation and use on every
coordinate of $J$ the same local transporting coset $gX$, taken
from one of these coordinates. This still transports both paths
and the assigned local pairs. Choose lifts $g_\epsilon\in gX$
carrying the indicated representatives to their targets after
$\gamma$. The element
\[
 (gX,\tau_o\gamma\tau_{o'}^{-1})
\]
stabilizes the base local pair. Hence, up to simultaneous change of
basis on the local representation space,
\[
 \PP_{o,\epsilon}^{g_\epsilon,\gamma}
 \ \simeq\
 \mu_{*,(gX,\tau_o\gamma\tau_{o'}^{-1})}^{\tau_{o'}}
             \PP_{o',\epsilon}.
\]
Here the functions are evaluated on the target quotient, using the
chosen coordinate identifications. The scalar function is independent
of the endpoint. In each $J$ use one and the same intertwiner in all
positions. Its tensor power commutes with the permutation matrices,
which are rational. After reordering the tensor factors by the
transporting permutation, the comparison function is therefore the
product of the displayed local functions on the base entries, with
no further factor from the permutations. It agrees on the two sides.

The original mixed coset differs from this chosen one by an ordinary
stabilizer in $Q$. Its comparison function depends only on the common
factor set by \eqref{eq:pure}. Composing the two comparisons thus proves equality for the original
mixed coset. In particular the auxiliary choice of repeated local
transporters need not preserve $C$.

We next check the block condition after factoring out the central kernel.
The matrices $\PP_i$ are trivial on $W/W_0$ and descend to
$\bar H_i$ in $\bar L=L/(W/W_0)$ with base $V$. We use bars for
this quotient. The factor sets and mixed comparisons are unchanged.
The central scalar condition persists because an element centralizing
$V$ lifts to one centralizing $V_0$, by the commutator argument
using perfectness. The last term of each normal chain lies in every
defect group of its chain block. Thus if $E_i$ is such a defect
group in $V$, then $C_{\bar L}(E_i)\leq\bar H_i$. Indeed any such
element fixes the chain, and on writing it as $vh$ with $v\in V$,
$h\in\bar H_i$, the element $v$ lies in the chain stabilizer in $V$.

We apply \cite[Theorem 4.3]{Sp}. For $x$ in the ramification group
in that criterion, it suffices to compare the reduced scalars of
the matrices on the sums of $x^V\cap\bar H_i$, since
$x^{\langle V,x\rangle}=x^V$. We have $x\in V C_{\bar L}(E_1)$.
The defect group $E_1$ can be taken as the image of a product of
local defect groups. Each has nontrivial image on its simple factor.
For a positive local length this follows from the last term, and at
length zero it follows from the hypothesis on the block. In particular
$E_1$ has elements supported nontrivially on each individual simple
factor modulo the centre. Hence $x$ cannot permute the factors.
The same is true of a lift $y\in L$.

If $y^{V_0}\to x^V$ is injective, it is bijective, also on the
intersections with the corresponding stabilizers. Upstairs each
matrix sum is the tensor product of its local matrix sums, since
$y$ fixes the factors. For each local entry the two reduced scalars
agree by the local block isomorphism. Indeed the implication from (ii) to (i)
in \cite[Theorem~4.3, p.~1089]{Sp} proves this equality for
\emph{every} local entry, by restriction to the group generated
by the entry and the local base. Thus the tensor product gives
the required comparison downstairs.

Otherwise $y^s=yz$ for some $s\in V_0$ and
$1\ne z\in W/W_0$. Write $s=(s_j)_j$ and $z=(z_j)_j$, and choose
$j$ with $z_j\ne 1$. The central character of $X/D_j$ is faithful
on its centre, so its value $\bar\lambda_j(z_j)$ is not $1$.
Regard $s_j,z_j$ as supported in this one position. Since $y$
fixes the factors we have $y^{s_j}=yz_j$. Multiplication by the
image of $z_j$ in $V$ therefore permutes $x^V$ and also each
$x^V\cap\bar H_i$, since this image is central in $V$ and belongs
to both chain stabilizers. It multiplies each matrix sum by
$\bar\lambda_j(z_j)$. Both sums are zero already in characteristic
zero. This proves the criterion without dividing by a fibre size.

Transport back to the original coordinates. Restrict the common
ambient group and the two stabilizers to the elements preserving
$C$ before taking their images modulo $W$. The block isomorphism
restricts since the intermediate groups now form a subfamily of
the previous ones. Inflate along $K\to V$ with kernel $W/C$ by
\cite[Corollary 4.4]{Sp}. Its proof uses precisely the inflated
matrices, so the mixed comparisons still agree. The stabilizers
obtained are the required ones by the chain correspondence and
the lifting of automorphisms. This argument uses no inclusion
between $C$ and $W_0$.

Finally, suppose that $K$ is normal in an arbitrary finite
group $A$. We show how to use the matrices just constructed
in $K\rtimes\Aut(K)$. For $a\in A$ write $\iota_a(k)=aka^{-1}$,
and choose a section $u\mapsto s_u$ of $A\to A/K$ with $s_1=1$.
For $f\in A$ put
\[
 t(f)=(fs_u^{-1},\iota_{s_u}),\qquad u=fK .
\]
Then $t(kfl)=kt(f)l$ for $k,l\in K$. Denote the two projective
representations in the holomorph by $\PP_i$, their common factor
set by $\alpha$ and their common scalar on the centralizer of
$K$ by $\xi$. On the respective stabilizers in $A$ set
$\PP'_i(f)=\PP_i(t(f))$.
Indeed, $t(f)$ acts on $K$ as $f$ does. Thus it stabilizes
a pair if and only if $f$ does, and the same holds for its
$K$-orbit. For $v=gK$ and $r=s_{uv}^{-1}s_us_v\in K$ we get
\[
 t(f)t(g)=t(fg)c,\qquad
 c=(r^{-1},\iota_r)\in C_{K\rtimes\Aut(K)}(K).
\]
In particular $c$ depends only on $u,v$. Omitting the quotient
maps in the arguments of $\alpha$, we get the factor
\[
 \alpha(t(f),t(g))\,\xi(c)/\alpha(t(fg),c).
\]
It is common to both sides and normalized on $K$, giving associated
representations. The map $t$ respects $K$-conjugation and sends
$C_A(K)$ into $C_{K\rtimes\Aut(K)}(K)$. On each coset of $K$
the map $t$ is injective. It therefore identifies each $K$-class
with the $K$-class of its image, also after intersection with
the respective stabilizers. The central scalars agree, and so do
the reduced class sum scalars, since the latter agree in the
holomorph for every element of the common ambient group by
\cite[proof of Theorem~4.3, p.~1089]{Sp}. As in
Section~\ref{sec:prelim}, the last term of each chain gives
the required inclusion of centralizers. Hence the same criterion
gives the block condition in $A$.

For the mixed comparison let $a_i\in aK$ be the chosen lifts.
The same calculation gives
\[
 t(a_i)t(f)t(a_i)^{-1}=t(a_i f a_i^{-1})c'
\]
where $c'=(r'^{-1},\iota_{r'})$ with
$r'=s_{uvu^{-1}}^{-1}s_u s_v s_u^{-1}$ for $u=aK$, $v=fK$.
In particular $c'$ depends only on the two cosets. Thus we
multiply the comparison function at $t(f)$ for $(t(a_i),\gamma)$ by
\[
 \gamma\left(\frac{\alpha(t(a_i f a_i^{-1}),c')}{\xi(c')}\right)
\]
to give the comparison for $\PP'_i$ at $f$. This correction is
common to both sides. The matching itself is equivariant by
restriction along the action on $K$, completing the proof.
\end{proof}

It remains to consider the chains leaving a normal subgroup.
We will pass to the normalizer of the first term outside the
subgroup. Let us first see what this does to the defect groups.

Let $C\unlhd H$, let $B$ be a block of $H$ covering a block $b$
of $C$, and let $R\le H$ be a $p$-subgroup. Let $F$ be a block of $H_1=N_H(R)$ with $F^H=B$.
If $R\cap C$ is strictly smaller in order than a defect group of $b$, then for
$D_1\in\Def(F)$,
\begin{equation}\label{eq:larger}
             D_1\cap R N_C(R)>R .
\end{equation}
In fact, apply $\Br_R$ to the sum of the $H$-conjugates of $b$. As in
Lemma~\ref{lem:fong}, there is an $R$-stable conjugate $b_1$ with $F\Br_R(b_1)\ne0$. The
block of $CR$ over $b_1$ has idempotent $b_1$, since $CR/C$ is a $p$-group. Its defect
groups intersect $C$ in defect groups of $b_1$. The group $K=N_{CR}(R)=R N_C(R)$ is
normal in $H_1$. Some block $f$ of $K$ covered by $F$ satisfies $f\Br_R(b_1)=f$. If $R$
were a defect group of $f$, Brauer's first main theorem would give the same conclusion
for $b_1$ in $CR$, a contradiction. Now use the defect intersection theorem for $K\unlhd
H_1$ and $R\unlhd H_1$.

\begin{lemma}\label{lem:small}
Let $C\le M\le H$ be normal in $A$, with $M/C$ a $p$-group. Let $U\unlhd H$ be a
$p$-subgroup of $M$. Suppose a block $B$ of $H$ has a defect group $D$ satisfying
\[
       D\cap C\le Z(H),\qquad D\cap M>U.
\]
Then the matching problem starting at $U$ has a solution for $B$.
\end{lemma}
\begin{proof}
Induct on $|H|$. We may take $U=O_p(H)$ by Lemma~\ref{lem:radical} and restrict $A$ as
above. Choose a block $b$ of $C$ covered by $B$. If $H_b<H$, use Lemma~\ref{lem:fong} and
induction with $H_b,M\cap H_b,C$. The correspondent has a defect group of $B$ in $H_b$,
so the hypotheses persist. Otherwise $b$ is unique. We have $M=CQ$ with $Q=D\cap M$ a
defect group of the unique block of $M$ above $b$, and $C\cap Q\le Z(H)$.

For every nontrivial chain let $R$ be its second term. Only $R$ contained in a conjugate
of $D$ can contribute, by Lemma~\ref{lem:brauer}. If $|R\cap M|<|Q|$, separate the chains
by the $H$-class of $R$ and the block $F$ of $N_H(R)$ inducing $B$. Deleting $U$ gives
exactly the chains starting at $R$ in $N_H(R)$, with parity reversed. This uses normality
of the chains and $U\unlhd H$. Apply induction with
\[
 H_1=N_H(R),\qquad M_1=R N_M(R),\qquad C_1=N_C(R)
\]
in the ambient group $N_A(R)$. Indeed $H_1<H$, $M_1/C_1$ is a $p$-group, and $D_1\cap
C_1\le Z(H_1)$ since $D_1\in\Def(F)$ is contained in a conjugate of $D$. Apply
\eqref{eq:larger} with $M$ in place of $C$ to get $D_1\cap M_1>R$. Restoring $U$ gives
the desired matching on these chains by Section~\ref{sec:prelim}. As usual one first
chooses representatives for the mixed action on the indices and then transports.

Otherwise $R\cap M$ is a conjugate of $Q$. Insert $R\cap M$ immediately before $R$ if it
is smaller than $R$, and remove $R$ if $R\le M$ and the chain continues. These operations
are inverse since a subsequent term cannot have larger intersection with $M$. They
preserve the ambient stabilizer and the last term. The only orbits left have chains $(U)$
and $(U<Q)$ up to conjugacy. Theorem~\ref{thm:dgn} with $X=H$ matches them. In fact
$\Br_Q(B)$ is a single block of $N_H(Q)$ and gives exactly the second fibre by
Lemma~\ref{lem:brauer}. Every mixed stabilizer of $B$ preserves $b$ and can be adjusted
by $H$ to fix $Q$. This proves equivariance and completes the induction.
\end{proof}

We return to the chains leaving a normal subgroup. At each
passage to a normalizer we replace the normal subgroup by a
centralizer. This allows us to apply
Conjecture~\ref{conj:gctc} only with a central initial term,
even though the initial term of the chain in the normalizer
may be noncentral. Compare \cite[Proposition~5.11 and
Theorem~5.2]{Rossi}.

\begin{proposition}\label{prop:canc}
Let $C\le H$ be normal in $A$. Let $U$ be a normal $p$-subgroup of $H$ centralized by
$C$, and put $Z_0=C\cap U\le Z(H)$. Suppose $B$ is a block of $H$ with $D\in\Def(B)$ and
$D\cap C>Z_0$. Assume the following.
\begin{enumerate}
\item The blocks of $C$ covered by $B$ admit the matchings of Conjecture~\ref{conj:gctc}
at $Z_0$ in every ambient group.
\item $\GCTC$ holds for every $Y$ with $\cS_p(Y)\subseteq\cS_p(H)$ and $m(Y)<m(H)$.
\end{enumerate}
Then there is a matching for $B$ starting at $U$.
\end{proposition}
\begin{proof}
Induct on $|H:U|$, taking $U=O_p(H)$ and $A=N_A(U)$ as before. The chains inside $CU$
correspond to chains in $C$ starting at $Z_0$ by intersection with $C$, with inverse
given by multiplication by $U$. Since $[C,U]=1$, this preserves normality in both
directions. Stabilizers in $A$ are unchanged. Apply Lemma~\ref{lem:clift} with $K=C$ to
obtain the matching on these chains.

For any remaining chain let $V$ be the first term outside $CU$. If $V\cap CU>U$, insert
or remove $V\cap CU$ just before $V$. This preserves the last term, normality and the
entire stabilizer. Otherwise $V$ is the second term and $V\cap C=Z_0$. As before we work
in $H_1=N_H(V)$, with $A_1=N_A(V)$ and a block $F$ inducing $B$. Put
\[
 C_1=C_C(V),\qquad M_1=V N_C(V).
\]
These groups are normal in $A_1$ and $M_1/C_1$ is a $p$-group. Indeed $[N_C(V),V]\le
Z_0$, so the action of $N_C(V)$ on $V$ factors through a subgroup of
$\operatorname{Hom}(V/Z_0,Z_0)$ by taking commutators. By \eqref{eq:larger}, $D_1\cap
M_1>V$ for $D_1\in\Def(F)$. If $D_1\cap C_1=Z_0$, we can apply Lemma~\ref{lem:small} to
$C_1\le M_1\le H_1$ with initial term $V$.
Otherwise we use the present induction for $C_1,H_1,V$, since $C_1\cap V=Z_0$ and
$[C_1,V]=1$. Indeed $Z(H)\le H_1<H$, whence
\[
 m(C_1)\le m(H_1)<m(H),\qquad |H_1:V|<|H:U|.
\]
The first inequality follows from $C_1\cap Z(H_1)\le Z(C_1)$.
Hence (2) for $H$ gives (1) for $C_1$ as well as (2) for $H_1$.
Putting $U$ back into the chains and transporting the matchings
now gives the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:reduction}]
We argue by induction on $m(G)$. Notice that the hypothesis on
covering groups is inherited by every $X$ with
$\cS_p(X)\subseteq\cS_p(G)$. Let $A,B,Z,d$ be as in
Conjecture~\ref{conj:gctc} and let $D\in\Def(B)$. We may assume
that $Z=O_p(G)$ by Lemma~\ref{lem:radical}. Replacing $A$ by the
projection of $(A\times\cH)_B$, we may also assume that every
$a\in A$ fixes $B$ up to Galois conjugacy.

Let $N\unlhd A$ with $N\le G$ and let $b$ be a block of $N$
covered by $B$. If $G_b<G$, then $Z(G)\le G_b$ and hence
$m(G_b)<m(G)$. The Fong--Reynolds correspondent has a defect
group of $B$, so induction and Lemma~\ref{lem:fong} give the
required matching. We may thus assume that for every such $N$
there is just one covered block. In particular, it is fixed by
$(A\times\cH)_B$.

Now suppose that $Z\le N$ and $N\nleq Z(G)$. If $D\cap N=Z$,
the assertion follows from Proposition~\ref{prop:central}.
We may therefore assume that $D\cap N>Z$ for every such $N$.
Taking $N=ZO_{p'}(G)$ shows that $O_{p'}(G)\le Z(G)$, so
the Fitting subgroup of $G$ is $Z(G)$. Since the generalized
Fitting subgroup is self-centralizing, $G$ has a component.
Indeed, otherwise $G=Z(G)$, contrary to $D>Z=O_p(G)$.
This is the argument in the proof of \cite[Theorem~6.7]{Rossi}.

Let $K$ be the product of the components in one $A$-orbit.
Then $K$ is a central product of quasisimple groups covering
the same simple group $S$. Its centre is abelian and normal
in $G$, so $Z(K)\le Z(G)$. Applying the preceding paragraph
to $N=KZ$ gives
\[
 D\cap K>K\cap Z=O_p(K).
\]
In particular $p$ divides $|S|$. The unique block of $K$ covered
by $B$ lifts to a product block on the direct product of the
universal covers. Its defect groups have nontrivial image in at
least one simple factor. In fact, they have nontrivial image in
every factor, since Galois conjugation preserves defect groups
and the projection of $(A\times\cH)_B$ permutes the components
of $K$ transitively. Proposition~\ref{prop:product} thus gives
the matching on $K$. Applying Proposition~\ref{prop:canc} with
$C=K$, $H=G$ and $U=Z$ completes the proof.
\end{proof}

\section*{Acknowledgements}

This manuscript was written by ChatGPT. I think of it as belonging to the
mathematical community and make no claim to priority. My hope is simply
that it may provide the community with some further material for the study
and understanding of mathematics. As it is not too long, I thought it worth
circulating.

Starting from Theorem~\ref{thm:reduction}, AI can provide a proof of the
Galois character triple conjecture. The proof is very long and is, to my
mind, difficult to read. I am not sure how useful it would be in its
present form, so I have chosen not to circulate it.
Perhaps experts in the field will find a better proof in the future.

\end{document}